\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\renewcommand{\det}{\operatorname{det}}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\dc}{dc}
\DeclareMathOperator{\sdc}{sdc}
\DeclareMathOperator{\pfc}{pfc}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\ChowRank}{ChowRank}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title[Determinantal Complexity of Universal Chow Polynomials]{Exact Determinantal Complexity of Universal Sums of Products of Linear Forms}

\author{Rongyu Xu}
\address{Johns Hopkins University, Baltimore, MD 21218, USA}
\email{rxu37@jh.edu}

\date{20 December 2026}


\begin{document}

\begin{abstract}
Let $F_{r,d} = \sum_{i=1}^r \prod_{j=1}^d x_{i,j}$ ($r,d \ge 1$) be the universal sum of $r$ products of $d$ linear forms. For $r \ge 3$ and $d \ge 4$, classical singularity and Hessian bounds on its affine determinantal complexity $\operatorname{dc}_K(F_{r,d})$ fall below $r(d-1)+1$, and Ju asked whether $\operatorname{dc}(F_{r,d}) = r(d-1)+1$ for $r \ge 3, d \ge 5$. Using a formal power-series lattice restriction lemma and Rado's theorem at subset-sum-free points, we prove $\operatorname{dc}_K(F_{r,d}) = r(d-1)+1$ for $r \ge 3, d \ge 1$ (and $d$ for $r \in \{1,2\}$) over every field $K$ of arbitrary characteristic, settling Ju's question affirmatively. For $r \ge 2$, we prove the exact symmetric determinantal complexity $\operatorname{sdc}_K(F_{r,d}) = 2r(d-1)+1$ over subfields $K \subseteq \mathbb{R}$ ($d \ge 2$) and over characteristic $\neq 2$ ($d \in \{2,3\}$), plus the all-field half-size Pfaffian complexity bound $\operatorname{pfc}_K(F_{r,d}) \ge 1 + \lceil r(d-1)/2 \rceil$ ($r \ge 4, d \ge 2$). Comparing $F_{3,3}$ with the $3 \times 3$ permanent, we prove $\operatorname{pfc}_K(\operatorname{perm}_3) = 3 < 4 = \operatorname{pfc}_K(F_{3,3})$ over every field, while for $\operatorname{char}(K) \neq 2$ both satisfy $\operatorname{sdc}_K = 13$ and strict separation ($2 < 3 < 4$) of minimal polynomial, linear-power, and auxiliary-variable homogeneous multiplier degrees.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A central problem in algebraic complexity theory, originating with Valiant~\cite{Valiant1979}, is to determine the smallest matrix size $s$ such that a given polynomial $F(x_1,\dots,x_N)$ can be written as the determinant of an $s \times s$ matrix of affine linear forms. Alongside Valiant's permanent versus determinant problem~\cite{MignonRessayre2004,CaiChenLi2010,Grenet2011,LandsbergRessayre2017,Sheshadri2026a,Sheshadri2026b}, it is natural to ask for the exact determinantal complexity of the simplest universal multilinear families arising from depth-three arithmetic circuits and Chow decompositions.

Fix a field $K$ and integers $r,d \ge 1$. Consider the universal Chow polynomial in $rd$ independent variables $X = (x_{i,j})_{1 \le i \le r,\, 1 \le j \le d}$:
\begin{equation}
\label{eq:Frd}
F_{r,d}(X) \;=\; \sum_{i=1}^r \prod_{j=1}^d x_{i,j}.
\end{equation}
Any nonzero homogeneous polynomial $F$ of degree $d$ whose ordinary Chow rank (the minimum number of products of $d$ linear forms summing to $F$) is at most $r$ is obtained from $F_{r,d}$ by linear substitution. This paper investigates what algebraic information is preserved and what is lost when transferring between Chow decompositions and affine matrix representations (determinantal, symmetric determinantal, and Pfaffian). Determining the exact determinantal complexity of $F_{r,d}$ establishes the sharp worst-case forward cost of passing from Chow rank to determinantal size; comparing $F_{3,3}$ with the $3 \times 3$ permanent $\perm_3$ shows that, when $\operatorname{char}(K) \neq 2$, distinct Chow ranks can yield identical determinantal and symmetric determinantal complexities and multiplier hierarchies while reversing their strict ordering under Pfaffian complexity ($\pfc_K(\perm_3) = 3 < 4 = \pfc_K(F_{3,3})$ over every field, versus $\ChowRank_K(F_{3,3}) = 3 < 4 = \ChowRank_K(\perm_3)$); and lower-Hessenberg permanents show that the reverse transfer suffers an exponential loss.

\begin{definition}[Matrix complexities and multiplier degrees]
\label{def:complexities}
Let $K$ be a field and let $F \in K[x_1,\dots,x_N]$ be a nonzero homogeneous polynomial of degree $d \ge 1$. Throughout, the minimum over an empty set is taken to be $+\infty$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item The \emph{determinantal complexity} $\dc_K(F)$ is the smallest integer $s \ge 1$ such that $F(x) = \det\bigl(A_0 + \sum_{k=1}^N x_k A_k\bigr)$ as polynomials in $K[x_1,\dots,x_N]$ for some matrices $A_0,A_1,\dots,A_N \in \mathrm{Mat}_{s \times s}(K)$.
\item The \emph{symmetric determinantal complexity} $\sdc_K(F)$ is the smallest $s \ge 1$ such that $F(x) = \det\bigl(A_0 + \sum_{k=1}^N x_k A_k\bigr)$ with every $A_k \in \mathrm{Mat}_{s \times s}(K)$ symmetric ($A_k^\top = A_k$).
\item The \emph{Pfaffian complexity} $\pfc_K(F)$ is the smallest integer $s \ge 1$ such that $F(x) = \Pf\bigl(A_0 + \sum_{k=1}^N x_k A_k\bigr)$ for alternating matrices $A_0,\dots,A_N \in \mathrm{Mat}_{2s \times 2s}(K)$ (that is, skew-symmetric with zero diagonal).
\item Using an auxiliary homogenizing variable $z$ or only the original variables $x = (x_1,\dots,x_N)$, define the three homogeneous determinantal multiplier degrees (auxiliary-variable, original-variable linear-power, and general polynomial)
\begin{align*}
k_z(F) &\;=\; \min\bigl\{k \ge 0 : z^k F(x) = \det M(x,z)\bigr\}, \\
k_{\mathrm{phys}}(F) &\;=\; \min\bigl\{k \ge 0 : L(x)^k F(x) = \det M(x) \text{ for some } 0 \neq L \in K[x]_1\bigr\}, \\
k_{\mathrm{poly}}(F) &\;=\; \min\bigl\{\deg H : H(x) F(x) = \det M(x) \text{ for some } 0 \neq H \in K[x] \text{ homogeneous}\bigr\},
\end{align*}
where in each case $M$ is a square matrix of homogeneous linear forms in the indicated variables.
\end{enumerate}
\end{definition}

Homogenizing an affine representation $F(x) = \det(A_0 + \sum x_k A_k)$ with respect to $z$, specializing $z = 1$, and substituting $z = L(x)$ for a nonzero linear form $L$ gives
\begin{equation}
\label{eq:mult-chain}
k_{\mathrm{poly}}(F) \;\le\; k_{\mathrm{phys}}(F) \;\le\; k_z(F) \;=\; \dc_K(F) - d.
\end{equation}
Moreover, setting $M_0 = \bigl(\begin{smallmatrix} 0 & A \\ -A^\top & 0 \end{smallmatrix}\bigr)$ yields $\Pf(M_0) = (-1)^{\binom{s}{2}}\det(A)$ (so negating one row and column when $\binom{s}{2}$ is odd matches $\det(A)$), giving $\pfc_K(F) \le \dc_K(F)$ for every $F$.

\subsection{Why classical lower bounds stall: a worked example}

A standard directed-path construction (Lemma~\ref{lem:upper-dc}) expresses $F_{r,d}$ as the determinant of an $(r(d-1)+1) \times (r(d-1)+1)$ affine matrix over $\mathbb{Z}$, while for $r=2$ a $d \times d$ cyclic bidiagonal matrix gives $\dc_K(F_{2,d}) = d$. Recently, Ju~\cite{Ju2026} studied determinantal complexity via affine linear subspaces and Hessian rank loci, proved $\dc_{\mathbb{C}}(F_{r,d}) = r(d-1)+1$ for $r \ge 3$ and $d \in \{2,3,4\}$ (\cite[Theorem~1.5]{Ju2026}) together with the lower bound $\dc_{\mathbb{C}}(F_{r,d}) \ge 3r+1$ for $r \ge 3$ and $d \ge 4$, showed that the Hessian-rank-locus method itself caps out at $1 + \lceil 3c/2 \rceil = 3r+1$ independently of $d$ (\cite[Remark~4.10(ii)]{Ju2026}), and posed the following open problem (\cite[Question~1.7]{Ju2026}):
\[
\text{\emph{Does the equality }} \dc(F_{r,d}) = (d-1)r + 1 \text{\emph{ hold for all }} r \ge 3 \text{\emph{ and }} d \ge 5?
\]

\begin{example}[How nonzero affine restriction breaks through at $F_{3,5}$]
\label{ex:F35}
Consider $F_{3,5} = \prod_{j=1}^5 x_{1,j} + \prod_{j=1}^5 x_{2,j} + \prod_{j=1}^5 x_{3,j}$ in $N = 15$ variables over $\mathbb{C}$, where the path-matrix upper bound is $3(5-1)+1 = 13$.
\begin{itemize}[leftmargin=1.5em]
\item The singular locus $\Sing(V(F_{3,5}))$ consists of $\binom{5}{2}^3 = 1000$ coordinate subspaces of codimension $2r = 6$. The Alper--Bogart--Velasco singularity bound~\cite{AlperBogartVelasco2017} therefore gives only $\dc_{\mathbb{C}}(F_{3,5}) \ge 6 + 1 = 7$.
\item At the smooth zero $p \in V(F_{3,5})$ with block entries $(1,1,1,1,1)$, $(1,1,1,1,1)$, and $(-2,1,1,1,1)$ (so $F_{3,5}(p) = 1 + 1 - 2 = 0$), each $5 \times 5$ diagonal block of $\Hess(F_{3,5})(p)$ is diagonally congruent to a nonzero scalar multiple of $J_5 - I_5$ (where $J_5$ is the $5 \times 5$ all-ones matrix, so $\det(J_5 - I_5) = 4 \neq 0$ in $\mathbb{C}$), so $\rk \Hess(F_{3,5})(p) = 15$. The Mignon--Ressayre bound~\cite{MignonRessayre2004} therefore gives only $\dc_{\mathbb{C}}(F_{3,5}) \ge \lceil 15/2 \rceil = 8$.
\item Ju's Hessian-locus lower bound~\cite[Theorem~1.5 and Remark~4.10(ii)]{Ju2026} gives $\dc_{\mathbb{C}}(F_{3,5}) \ge 3 \cdot 3 + 1 = 10$, hitting the intrinsic $3r+1$ ceiling of that method and still $3$ short of $13$.
\end{itemize}
These methods rely on linear subspaces inside the zero locus $\{F_{3,5} = 0\}$ or second-order derivatives alone. We instead evaluate at a \emph{nonzero} point $x$ (such as the all-ones point $\mathbf{1} \in \mathbb{C}^{15}$). Because $\codim \Sing(V(F_{3,5})) = 6 > 4$, any $s \times s$ affine representation $M(y)$ has corank $1$ at the origin. Writing $M = \bigl(\begin{smallmatrix} a & b^\top \\ c & B \end{smallmatrix}\bigr)$ with $B(0) = I_{s-1}$ and freezing the formal Schur vector $w(t) = B(tx)^{-1}c(tx)$ imposes at most $s-1$ linear constraints over $\mathbb{C}((t))$. Passing to a saturated $\mathbb{C}[[t]]$-lattice and specializing $t=0$ produces a subspace $U_x \subseteq \mathbb{C}^{15}$ of dimension at least $15 - s + 1$ on which $F_{3,5}|_{x + U_x}$ is affine. On the other hand, Rado's independent-transversal theorem for linear matroids~\cite{Rado1942} forces $\dim U_x \le r = 3$ for any such affine restriction. Hence $16 - s \le 3$, yielding $s \ge 13$. Over an arbitrary (possibly finite or positive-characteristic) field $K$, passing to the algebraic closure $\overline{K}$ and choosing subset-sum-free block weights $\lambda_1,\lambda_2,\lambda_3 \in \overline{K}^\times$ yields the same lower bound $s \ge 13$ via $U_x \subseteq \overline{K}^{15}$.
\end{example}

\subsection{Main results}

In Theorem~\ref{thm:main-dc}, we settle Ju's Question~1.7 affirmatively over every field of arbitrary characteristic, completing the exact formula for all $(r,d)$.

\begin{theorem}[Exact determinantal complexity of $F_{r,d}$]
\label{thm:main-dc}
Let $K$ be any field of arbitrary characteristic, and let $r,d \ge 1$ be integers. Then
\begin{equation}
\label{eq:main-dc}
\dc_K(F_{r,d}) \;=\;
\begin{cases}
d, & r \in \{1,2\}, \\
r(d-1) + 1, & r \ge 3.
\end{cases}
\end{equation}
\end{theorem}

\begin{corollary}[Sharp Chow-to-determinant transfer]
\label{cor:transfer}
Over any field $K$, every nonzero homogeneous polynomial $F$ of degree $d \ge 1$ with $\ChowRank_K(F) = r$ satisfies $\dc_K(F) \le d$ for $r \in \{1,2\}$ and $\dc_K(F) \le r(d-1) + 1$ for $r \ge 3$. For every $r \ge 3$ and $d \ge 2$, this upper bound is sharp (attained by $F_{r,d}$, which satisfies $\ChowRank_K(F_{r,d}) = r$). Conversely, whenever $\dc_K(F) > d$ (which automatically forces $d \ge 2$),
\[
\ChowRank_K(F) \;\ge\; \max\!\left(3,\;\left\lceil \frac{\dc_K(F) - 1}{d - 1} \right\rceil\right).
\]
\end{corollary}

In Theorem~\ref{thm:main-sdc-pfc}, we extend the analysis to symmetric determinantal representations and Pfaffian representations of $F_{r,d}$.

\begin{theorem}[Symmetric determinantal and Pfaffian complexity of $F_{r,d}$]
\label{thm:main-sdc-pfc}
Let $r,d \ge 2$ be integers.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item Over every field $K$ with $\operatorname{char}(K) \neq 2$,
\begin{equation}
\label{eq:sdc-bounds}
\max\bigl(r(d-1) + 1 + \mathbf{1}_{d - 1 \neq 0 \text{ in } K}\,r,\;\mathbf{1}_{d \ge 3}(4r+1)\bigr) \;\le\; \sdc_K(F_{r,d}) \;\le\; 2r(d-1) + 1,
\end{equation}
where each indicator equals $1$ when its subscript holds and $0$ otherwise. In particular, exact equality
\[
\sdc_K(F_{r,d}) \;=\; 2r(d-1) + 1
\]
holds for every field $K$ with $\operatorname{char}(K) \neq 2$ whenever $d \in \{2,3\}$, and for every subfield $K \subseteq \mathbb{R}$ and all $r,d \ge 2$.
\item Over every field $K$ of arbitrary characteristic, $\pfc_K(F_{2,d}) = d$, $\pfc_K(F_{r,d}) \le r(d-1)+1$ for $r \ge 3$, and for all $r \ge 4$,
\begin{equation}
\label{eq:pfc-lb}
1 + \left\lceil \frac{r(d-1)}{2} \right\rceil \;\le\; \pfc_K(F_{r,d}) \;\le\; r(d-1) + 1.
\end{equation}
\end{enumerate}
\end{theorem}

For $r = 1$, a diagonal matrix gives $\sdc_K(F_{1,d}) = d$ and $\pfc_K \le \dc_K$ gives $\pfc_K(F_{1,d}) = d$ for every $d \ge 1$ and every field $K$.

Turning from universal Chow polynomials to the $3 \times 3$ permanent $\perm_3(X) = \sum_{\sigma \in S_3} \prod_{i=1}^3 x_{i,\sigma(i)}$, Alper, Bogart, and Velasco~\cite{AlperBogartVelasco2017} proved $\dc_K(\perm_3) = 7$ (hence $k_z(\perm_3) = 4$) over every field $K$ with $\operatorname{char}(K) \neq 2$. In Theorem~\ref{thm:perm3}, we determine the exact Pfaffian complexity, symmetric determinantal complexity, and all three homogeneous multiplier degrees of both $\perm_3$ and $F_{3,3}$.

\begin{theorem}[Exact invariants of $\perm_3$ and $F_{3,3}$]
\label{thm:perm3}
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item There is an explicit $6 \times 6$ homogeneous linear alternating matrix $A_6(X)$ with entries in $\{0, \pm x_{i,j}\}$ satisfying $\Pf(A_6(X)) = \perm_3(X)$ identically in $\mathbb{Z}[X]$, and an explicit $8 \times 8$ affine alternating matrix $A'_8(X)$ over $\mathbb{Z}[X]$ satisfying $\Pf(A'_8(X)) = F_{3,3}(X)$ identically in $\mathbb{Z}[X]$, while $F_{3,3}$ admits no $6 \times 6$ affine alternating representation over any field. Consequently, over every field $K$ of arbitrary characteristic,
\[
\pfc_K(\perm_3) \;=\; 3 \;<\; 4 \;=\; \pfc_K(F_{3,3}).
\]
\item Over every field $K$ with $\operatorname{char}(K) \neq 2$,
\[
\sdc_K(\perm_3) \;=\; \sdc_K(F_{3,3}) \;=\; 13,
\]
and both polynomials exhibit strict three-way multiplier separation:
\begin{align*}
k_{\mathrm{poly}}(\perm_3) = 2 &\;<\; k_{\mathrm{phys}}(\perm_3) = 3 \;<\; k_z(\perm_3) = 4, \\
k_{\mathrm{poly}}(F_{3,3}) = 2 &\;<\; k_{\mathrm{phys}}(F_{3,3}) = 3 \;<\; k_z(F_{3,3}) = 4.
\end{align*}
\end{enumerate}
\end{theorem}

Finally, we record a sharp contrast showing that Corollary~\ref{cor:transfer} cannot be inverted polynomially: linear determinantal complexity does not yield a polynomial upper bound on ordinary Chow rank, even for structured subpermanents. Let $H_n(X)$ be the $n \times n$ lower-Hessenberg permanent obtained from $\perm_n(X)$ by setting $x_{i,j} = 0$ for all $j > i + 1$.

\begin{proposition}[Non-invertibility of the transfer bridge]
\label{prop:hessenberg}
For every field $K$ of arbitrary characteristic and every integer $n \ge 2$,
\[
\dc_K(H_n) \;=\; \pfc_K(H_n) \;=\; n, \qquad
\ChowRank_K(H_n) \;\ge\; \left(\frac{3}{2}\right)^{\lfloor n/2 \rfloor}.
\]
Furthermore, for every field $K$ with $\operatorname{char}(K) \neq 2$, the pair $(F_{3,3}, \perm_3)$ has identical invariants $\dc_K = 7$, $\sdc_K = 13$, $k_{\mathrm{poly}} = 2$, $k_{\mathrm{phys}} = 3$, and $k_z = 4$, yet reverses its strict ordering between Chow rank ($\ChowRank_K(F_{3,3}) = 3 < 4 = \ChowRank_K(\perm_3)$) and Pfaffian complexity ($\pfc_K(\perm_3) = 3 < 4 = \pfc_K(F_{3,3})$).
\end{proposition}

\subsection{Organization and notation}

In Section~\ref{sec:affine-restriction}, we develop the general regularity lemma at the origin (Lemma~\ref{lem:regularity}) together with the saturated-lattice affine-restriction lemmas for both determinantal representations (Theorem~\ref{thm:affine-restriction}) and Pfaffian representations (Proposition~\ref{prop:pf-restriction}). In Section~\ref{sec:proof-dc}, we combine these results with Rado's independent-transversal theorem to prove Theorem~\ref{thm:main-dc} and Corollary~\ref{cor:transfer}. In Section~\ref{sec:proof-sdc-pfc}, we prove Theorem~\ref{thm:main-sdc-pfc}, establishing the exact symmetric complexities via isotropic singular subspaces and real Hessian inertia, and the Pfaffian bounds via a zero-inverse alternating congruence. In Section~\ref{sec:perm3}, we prove Theorem~\ref{thm:perm3} using explicit matrices over $\mathbb{Z}$ and $\mathbb{Z}[1/2]$ (with their algebraic design mechanisms) and a normal-Hessian divisor obstruction modeled on Sheshadri's endpoint-space framework~\cite{Sheshadri2026b}. In Section~\ref{sec:hessenberg}, we prove Proposition~\ref{prop:hessenberg}, discuss limitations and open problems, and briefly record the companion exact verification script. The recurring symbols are collected in Table~\ref{tab:notation}.

\begin{table}[ht]
\centering
\caption{Summary of recurring notation for a field $K$ with algebraic closure $\overline{K}$ and a nonzero homogeneous degree-$d$ polynomial $F \in K[x_1,\dots,x_N]$.}
\label{tab:notation}
\begin{tabular}{@{}lp{0.58\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$F_{r,d}(X)$ & Universal Chow polynomial $\sum_{i=1}^r \prod_{j=1}^d x_{i,j}$ in $rd$ variables \\
$\perm_n(X)$, $H_n(X)$ & Full $n \times n$ permanent; lower-Hessenberg permanent ($x_{i,j}=0$ for $j>i+1$) \\
$\dc_K, \sdc_K, \pfc_K$ & Determinantal, symmetric determinantal, and half-size Pfaffian complexity \\
$k_z, k_{\mathrm{phys}}, k_{\mathrm{poly}}$ & Auxiliary-$z$, linear-power, and polynomial multiplier degrees \\
$\ChowRank_K(F)$ & Minimum number of products of $d$ linear forms over $K$ summing to $F$ \\
$\Sing(V(F))$ & Singular locus $\{y \in \overline{K}^N : F(y) = 0 \text{ and } \nabla F(y) = 0\}$ \\
$K[[t]]$, $K((t))$ & Formal power series ring and Laurent series field over $K$ \\
$n_+(A)$, $n_-(A)$ & Positive and negative inertia indices of a real symmetric matrix $A$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Regularity and Saturated-Lattice Affine Restriction}
\label{sec:affine-restriction}

We begin by recording the regularity condition at the origin for determinantal, symmetric determinantal, and Pfaffian representations, paying careful attention to arbitrary characteristic. Part~(a) of Lemma~\ref{lem:regularity} is due to Alper, Bogart, and Velasco~\cite[Proposition~2.1]{AlperBogartVelasco2017}; we include a short characteristic-free proof alongside its symmetric and Pfaffian analogues.

\begin{lemma}[Origin regularity from singular-locus codimension]
\label{lem:regularity}
Let $K$ be any field with algebraic closure $\overline{K}$, and let $F \in K[x_1,\dots,x_N]$ be a nonzero homogeneous polynomial of degree $d \ge 2$ with singular locus $\Sing(V(F)) = \{y \in \overline{K}^N : F(y) = 0,\, \nabla F(y) = 0\}$ of codimension $c = \codim_{\overline{K}^N} \Sing(V(F))$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item If $c > 4$ and $F(y) = \det M(y)$ for an $s \times s$ affine linear matrix $M$ over $K$, then $\rk M(0) = s - 1$.
\item If $c > 3$, $\operatorname{char}(K) \neq 2$, and $F(y) = \det S(y)$ for an $s \times s$ symmetric affine linear matrix $S$ over $K$, then $\rk S(0) = s - 1$.
\item If $c > 6$ and $F(y) = \Pf A(y)$ for a $2s \times 2s$ alternating affine linear matrix $A$ over $K$, then $\rk A(0) = 2s - 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $d \ge 2$, we have $F(0) = 0$, so $M(0)$ and $S(0)$ have rank at most $s-1$, while the alternating matrix $A(0)$ has even rank at most $2s-2$.

For (a), let $\mathcal{D}_{s-2} \subset \mathrm{Mat}_{s \times s}(\overline{K})$ be the variety of $s \times s$ matrices of rank at most $s-2$. Over any field, $\mathcal{D}_{s-2}$ has codimension $2^2 = 4$ in $\mathrm{Mat}_{s \times s}(\overline{K})$. Viewing $M : \mathbb{A}^N_{\overline{K}} \to \mathrm{Mat}_{s \times s}(\overline{K})$ as an affine linear map, at every point $y \in M^{-1}(\mathcal{D}_{s-2})$ all $(s-1) \times (s-1)$ minors of $M(y)$ vanish, so $\adj(M(y)) = 0$. By Jacobi's polynomial identity $\partial_{y_k} \det M = \tr(\adj(M) \partial_{y_k} M)$ (valid over $\mathbb{Z}$, hence over every field), both $F(y) = 0$ and $\nabla F(y) = 0$, so $M^{-1}(\mathcal{D}_{s-2}) \subseteq \Sing(V(F))$. If $\rk M(0) \le s-2$, then $0 \in M^{-1}(\mathcal{D}_{s-2})$, and by the affine intersection dimension theorem every irreducible component of $M^{-1}(\mathcal{D}_{s-2})$ through $0$ has codimension at most $4$ in $\mathbb{A}^N_{\overline{K}}$, contradicting $c > 4$. Hence $\rk M(0) = s-1$.

For (b), the variety of symmetric $s \times s$ matrices of rank at most $s-2$ has codimension $\binom{2+1}{2} = 3$ in $\operatorname{Sym}_s(\overline{K})$ when $\operatorname{char}(K) \neq 2$, and the identical pullback argument rules out $\rk S(0) \le s-2$ when $c > 3$.

For (c), the variety $\mathcal{A}_{2s-4}$ of alternating $2s \times 2s$ matrices of rank at most $2s-4$ has codimension $\binom{4}{2} = 6$ in $\bigwedge^2 \overline{K}^{2s}$ over every field. Expanding $\Pf(A)$ as a polynomial in the strictly upper-triangular entries $a_{i,j}$ ($i < j$) over $\mathbb{Z}$, the partial derivative $\partial \Pf(A) / \partial a_{i,j}$ equals $\pm \Pf(A_{\hat{i},\hat{j}})$, the Pfaffian of the $(2s-2) \times (2s-2)$ alternating principal submatrix obtained by deleting rows and columns $i,j$. Whenever $\rk A(y) \le 2s-4$, every $(2s-2) \times (2s-2)$ principal alternating submatrix is singular and thus has vanishing Pfaffian. Hence $A^{-1}(\mathcal{A}_{2s-4}) \subseteq \Sing(V(F))$. If $\rk A(0) \le 2s-4$, then $A^{-1}(\mathcal{A}_{2s-4})$ is nonempty and has codimension at most $6$ at $0$, contradicting $c > 6$. Thus $\rk A(0) = 2s-2$.
\end{proof}

We now prove our main geometric tool: an affine-restriction lemma that works at an \emph{arbitrary} point $x \in K^N$ (including points with $F(x) \neq 0$) without restricting characteristic.

\begin{theorem}[Regular affine-restriction lemma]
\label{thm:affine-restriction}
Let $K$ be any field and let $F \in K[x_1,\dots,x_N]$ be a homogeneous polynomial of degree $d \ge 1$. Suppose $F(y) = \det M(y)$ for an $s \times s$ affine linear matrix $M$ over $K$ with $\rk M(0) = s - 1$. Then for every point $x \in K^N$, there exists a $K$-linear subspace $U_x \subseteq K^N$ such that
\[
\dim_K U_x \;\ge\; N - s + 1
\qquad\text{and}\qquad
F|_{x + U_x} \text{ is a polynomial of total degree at most } 1
\]
(that is, for any basis $v_1,\dots,v_k$ of $U_x$, the polynomial $F\bigl(x + \sum_{u=1}^k z_u v_u\bigr) \in K[z_1,\dots,z_k]$ has total degree at most $1$).
\end{theorem}

\begin{proof}
If $s = 1$, then $F$ is linear and $U_x = K^N$ satisfies the conclusion; assume $s \ge 2$. Since $\rk M(0) = s - 1$, there exist $P, Q \in \mathrm{GL}_s(K)$ such that $P M(0) Q = \diag(0, I_{s-1})$. Rescaling the first row of $P$ by $(\det P \det Q)^{-1} \in K^\times$ leaves $P M(0) Q = \diag(0, I_{s-1})$ unchanged while achieving $\det(P)\det(Q) = 1$. Replacing $M(y)$ by $P M(y) Q$ therefore preserves $\det M(y) = F(y)$ over $K$ and brings $M$ to block form
\begin{equation}
\label{eq:block-M}
M(y) \;=\;
\begin{pmatrix}
a(y) & b(y)^\top \\
c(y) & B(y)
\end{pmatrix},
\qquad
a(0) = 0,\quad b(0) = 0,\quad c(0) = 0,\quad B(0) = I_{s-1},
\end{equation}
where $a(y) \in K[y]_1$, $b(y), c(y) \in K[y]_1^{s-1}$ are homogeneous linear in $y$, and $B(y) = I_{s-1} + DB(y)$ with $DB(y) \in \mathrm{Mat}_{s-1}(K[y]_1)$ homogeneous linear in $y$.

Fix $x \in K^N$ and work over the formal power series ring $K[[t]]$ and its fraction field $K((t))$. Because $B(tx) = I_{s-1} + t\,DB(x)$ reduces to $I_{s-1}$ modulo $t$, it is invertible in $\mathrm{GL}_{s-1}(K[[t]])$, and we set
\[
w(t) \;:=\; B(tx)^{-1} c(tx) \;\in\; K[[t]]^{s-1}.
\]
Consider the $K((t))$-linear subspace of $K((t))^N$ defined by the $s-1$ homogeneous linear equations
\begin{equation}
\label{eq:Et}
E_t \;:=\; \bigl\{h \in K((t))^N : c(h) - DB(h)\,w(t) = 0\bigr\}.
\end{equation}
By rank-nullity, $k := \dim_{K((t))} E_t \ge N - s + 1$. For every $h \in E_t$, linearity of $c$ and $DB$ gives
\[
c\bigl(t(x+h)\bigr) \;=\; c(tx) + t\,c(h) \;=\; B(tx)\,w(t) + t\,DB(h)\,w(t) \;=\; B\bigl(t(x+h)\bigr)\,w(t).
\]
Multiplying $M(t(x+h))$ on the right by the unimodular matrix $\bigl(\begin{smallmatrix} 1 & 0 \\ -w(t) & I_{s-1} \end{smallmatrix}\bigr)$ eliminates the lower-left block:
\[
M\bigl(t(x+h)\bigr)
\begin{pmatrix} 1 & 0 \\ -w(t) & I_{s-1} \end{pmatrix}
\;=\;
\begin{pmatrix}
a(t(x+h)) - b(t(x+h))^\top w(t) & b(t(x+h))^\top \\
0 & B(t(x+h))
\end{pmatrix}.
\]
Taking determinants yields the identity
\begin{equation}
\label{eq:schur-Et}
F\bigl(t(x+h)\bigr) \;=\; \det B\bigl(t(x+h)\bigr) \cdot \Bigl(a\bigl(t(x+h)\bigr) - b\bigl(t(x+h)\bigr)^\top w(t)\Bigr)
\end{equation}
for every $h \in E_t$.

Now define the saturated $K[[t]]$-lattice
\[
\mathcal{E} \;:=\; E_t \cap K[[t]]^N.
\]
If $u \in K[[t]]^N$ satisfies $tu \in \mathcal{E}$, then $tu \in E_t$, so $u \in E_t$ (as $E_t$ is a $K((t))$-subspace), whence $u \in \mathcal{E}$. Thus the quotient $K[[t]]^N / \mathcal{E}$ is finitely generated and torsion-free over the principal ideal domain $K[[t]]$, hence free. Consequently, $\mathcal{E}$ is a direct summand of $K[[t]]^N$ of rank $k \ge N - s + 1$. Choosing a $K[[t]]$-basis $h_1(t),\dots,h_k(t)$ of $\mathcal{E}$, their constant terms $v_u := h_u(0) \in K^N$ ($1 \le u \le k$) remain linearly independent over $K$, because $\mathcal{E} / t\mathcal{E}$ injects into $K[[t]]^N / tK[[t]]^N \cong K^N$. Set $U_x := \spn_K\{v_1,\dots,v_k\}$, so $\dim_K U_x = k \ge N - s + 1$.

Let $z = (z_1,\dots,z_k)$ be new commuting indeterminates and substitute $h(t,z) = \sum_{u=1}^k z_u h_u(t)$ into~\eqref{eq:schur-Et}, viewing both sides in the ring $K[z][[t]] \subset K[z]((t))$. By homogeneity of $F$ of degree $d$, $F(t(x + h(t,z))) = t^d F(x + h(t,z))$. Moreover,
\[
\det B\bigl(t(x + h(t,z))\bigr) \;=\; \det\bigl(I_{s-1} + t\,DB(x + h(t,z))\bigr) \;\in\; 1 + t\,K[z][[t]],
\]
which is a unit in $K[z][[t]]$ with constant term $1$. Dividing~\eqref{eq:schur-Et} by $t^d \det B(t(x + h(t,z)))$ in $K[z]((t))$ gives
\begin{equation}
\label{eq:specialize-t0}
\frac{F\bigl(x + \sum_{u=1}^k z_u h_u(t)\bigr)}{\det B\bigl(t(x + \sum_{u=1}^k z_u h_u(t))\bigr)}
\;=\;
t^{-d}\Bigl(a\bigl(t(x + \textstyle\sum_{u=1}^k z_u h_u(t))\bigr) - b\bigl(t(x + \textstyle\sum_{u=1}^k z_u h_u(t))\bigr)^\top w(t)\Bigr).
\end{equation}
Because $a$ and $b$ are linear in their argument and $w(t)$ does not depend on $z$, the right-hand side of~\eqref{eq:specialize-t0} has total degree at most $1$ in $z$ over $K((t))$. Hence every monomial $z^\alpha$ with $|\alpha| \ge 2$ has coefficient identically $0$ in the $K[z][[t]]$-expansion of the left-hand side. Setting $t = 0$ (extracting the $t^0$-coefficient of each $z^\alpha$), the denominator evaluates to $1$, so every monomial $z^\alpha$ with $|\alpha| \ge 2$ vanishes in $F\bigl(x + \sum_{u=1}^k z_u v_u\bigr) \in K[z_1,\dots,z_k]$. Therefore $F|_{x + U_x}$ is a polynomial of total degree at most $1$.
\end{proof}

An analogous argument gives an affine-restriction lemma for Pfaffian representations via a single zero-inverse alternating congruence that works identically in every characteristic, including characteristic $2$.

\begin{proposition}[Pfaffian affine-restriction lemma]
\label{prop:pf-restriction}
Let $K$ be any field and let $F \in K[x_1,\dots,x_N]$ be a homogeneous polynomial of degree $d \ge 1$. Suppose $F(y) = \Pf A(y)$ for a $2s \times 2s$ alternating affine linear matrix $A$ over $K$ with $\rk A(0) = 2s - 2$. Then for every $x \in K^N$, there exists a $K$-linear subspace $U_x \subseteq K^N$ such that
\[
\dim_K U_x \;\ge\; N - 2s + 2
\qquad\text{and}\qquad
F|_{x + U_x} \text{ is a polynomial of total degree at most } 1.
\]
\end{proposition}

\begin{proof}
If $s = 1$, then $F$ is linear and $U_x = K^N$ suffices; assume $s \ge 2$. Pick $Q_0 \in \mathrm{GL}_{2s}(K)$ whose first two columns span $\ker A(0)$. Rescaling the first column of $Q_0$ by $(\det Q_0)^{-1} \in K^\times$ gives $Q \in \mathrm{SL}_{2s}(K)$ whose first two columns still span $\ker A(0)$. Replacing $A(y)$ by the alternating matrix $Q^\top A(y) Q$ preserves $\Pf$ (as $\Pf(Q^\top A Q) = (\det Q)\Pf(A)$ over every commutative ring) and brings $A$ to block form
\[
A(y) \;=\;
\begin{pmatrix}
0 & a(y) & -c_1(y)^\top \\
-a(y) & 0 & -c_2(y)^\top \\
c_1(y) & c_2(y) & B(y)
\end{pmatrix},
\]
where $a(y) \in K[y]_1$, $c_1(y), c_2(y) \in K[y]_1^{2s-2}$ are homogeneous linear in $y$, and $B(y) = B_0 + DB(y)$ is $(2s-2) \times (2s-2)$ alternating with $B_0 = B(0)$ invertible ($\Pf(B_0) \neq 0$).

Fix $x \in K^N$. Over $K[[t]]$, $B(tx) = B_0 + t\,DB(x)$ is invertible since $\det B_0 = \Pf(B_0)^2 \neq 0$, so $w_2(t) := B(tx)^{-1} c_2(tx) \in K[[t]]^{2s-2}$. Define the $K((t))$-subspace
\[
E_t \;:=\; \bigl\{h \in K((t))^N : c_2(h) - DB(h)\,w_2(t) = 0\bigr\},
\]
which has dimension $k := \dim_{K((t))} E_t \ge N - (2s - 2)$. For every $h \in E_t$, setting $y := t(x+h)$ gives $c_2(y) = B(y) w_2(t)$.

Consider the single unimodular congruence matrix (never inverting $B(y)$)
\[
P_2 \;:=\;
\begin{pmatrix}
1 & 0 & 0 \\
0 & 1 & 0 \\
0 & -w_2(t) & I_{2s-2}
\end{pmatrix},
\qquad \det P_2 = 1.
\]
Because $B(y)$ is alternating, $v^\top B(y) v = \sum_i v_i^2 B(y)_{i,i} + \sum_{i<j} v_i v_j (B(y)_{i,j} + B(y)_{j,i}) = 0$ identically over every commutative ring (including in characteristic $2$), and $w_2(t)^\top B(y) = -(B(y) w_2(t))^\top = -c_2(y)^\top$. In particular, $c_2(y)^\top w_2(t) = w_2(t)^\top B(y)^\top w_2(t) = 0$, and direct block multiplication gives the alternating matrix
\[
P_2^\top A(y) P_2 \;=\;
\begin{pmatrix}
0 & a(y) + c_1(y)^\top w_2(t) & -c_1(y)^\top \\
-\bigl(a(y) + c_1(y)^\top w_2(t)\bigr) & 0 & 0 \\
c_1(y) & 0 & B(y)
\end{pmatrix}.
\]
The second row and column of $P_2^\top A(y) P_2$ have at most one potentially nonzero entry, namely $a(y) + c_1(y)^\top w_2(t)$ in position $(1,2)$ (and its negative in position $(2,1)$). Expanding the Pfaffian along vertex $2$ therefore yields, for every $h \in E_t$,
\begin{equation}
\label{eq:pf-identity}
F\bigl(t(x+h)\bigr) \;=\; \Pf\bigl(P_2^\top A(y) P_2\bigr) \;=\; \Bigl(a\bigl(t(x+h)\bigr) + c_1\bigl(t(x+h)\bigr)^\top w_2(t)\Bigr)\,\Pf\bigl(B(t(x+h))\bigr).
\end{equation}

Let $h_1(t),\dots,h_k(t)$ be a $K[[t]]$-basis of the saturated lattice $\mathcal{E} = E_t \cap K[[t]]^N$, let $v_u := h_u(0) \in K^N$ ($1 \le u \le k$), and set $U_x := \spn_K\{v_1,\dots,v_k\}$, so $\dim_K U_x = k \ge N - 2s + 2$. Substituting $h(t,z) = \sum_{u=1}^k z_u h_u(t)$ into~\eqref{eq:pf-identity}, we have $\Pf(B(t(x+h(t,z)))) \in \Pf(B_0) + t\,K[z][[t]]$, which is a unit in $K[z][[t]]$ with nonzero constant term $\Pf(B_0) \in K^\times$. Dividing~\eqref{eq:pf-identity} by $t^d \Pf(B(t(x+h(t,z))))$ in $K[z]((t))$ and setting $t = 0$ exactly as in Theorem~\ref{thm:affine-restriction} shows that $\Pf(B_0)^{-1} F\bigl(x + \sum_{u=1}^k z_u v_u\bigr) \in K[z_1,\dots,z_k]$ has total degree at most $1$. Hence $F|_{x+U_x}$ is a polynomial of total degree at most $1$.
\end{proof}

\section{Exact Determinantal Complexity of \texorpdfstring{$F_{r,d}$}{F\_\{r,d\}}}
\label{sec:proof-dc}

We now assemble the upper and lower bounds proving Theorem~\ref{thm:main-dc} and Corollary~\ref{cor:transfer}.

\begin{lemma}[Universal upper bounds over $\mathbb{Z}$]
\label{lem:upper-dc}
Let $K$ be any field and let $r,d \ge 1$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For $r=1$ and $r=2$, $\dc_K(F_{r,d}) \le d$.
\item For every $r \ge 1$ and $d \ge 1$, $\dc_K(F_{r,d}) \le r(d-1) + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $d = 1$, $F_{r,1} = \sum_{i=1}^r x_{i,1}$ is a $1 \times 1$ determinant, giving both bounds. Assume $d \ge 2$. For $r=1$, $F_{1,d} = \det \diag(x_{1,1},\dots,x_{1,d})$. For $r=2$, let $C_d$ be the $d \times d$ cyclic bidiagonal matrix with $x_{1,1},\dots,x_{1,d}$ on the main diagonal, $x_{2,1},\dots,x_{2,d-1}$ on the superdiagonal positions $(1,2),\dots,(d-1,d)$, $(-1)^{d-1} x_{2,d}$ in position $(d,1)$, and $0$ elsewhere. Only two permutations in $S_d$ have nonzero product in $C_d$: the identity and the $d$-cycle $(1,2,\dots,d)$ of sign $(-1)^{d-1}$. Hence $\det C_d = \prod_{j=1}^d x_{1,j} + \prod_{j=1}^d x_{2,j} = F_{2,d}$.

For (b), set $m := r(d-1)$ and index the $m$ internal states as $(i,t)$ for $1 \le i \le r$ and $1 \le t \le d-1$. Define row vector $b^\top \in K[X]^m$ with $b_{i,1} = x_{i,1}$ (and $0$ for $t \ge 2$), column vector $c \in K[X]^m$ with $c_{i,d-1} = x_{i,d}$ (and $0$ for $t \le d-2$), and the $m \times m$ strictly upper-triangular matrix $A$ with $A_{(i,t),(i,t+1)} = x_{i,t+1}$ for $1 \le t \le d-2$ and $0$ elsewhere. Let
\begin{equation}
\label{eq:path-matrix}
M_{r,d}(X) \;:=\;
\begin{pmatrix}
0 & -b^\top \\
c & I_m - A
\end{pmatrix}
\;\in\; \mathrm{Mat}_{(m+1)\times(m+1)}(\mathbb{Z}[X]).
\end{equation}
Since $I_m - A$ is upper unitriangular ($\det(I_m - A) = 1$) and $(I_m - A)^{-1} = \sum_{k=0}^{d-2} A^k$, the Schur complement formula yields
\[
\det M_{r,d}(X) \;=\; \det(I_m - A) \cdot \bigl(0 - (-b^\top)(I_m - A)^{-1} c\bigr) \;=\; b^\top (I_m - A)^{-1} c \;=\; \sum_{i=1}^r \prod_{j=1}^d x_{i,j} \;=\; F_{r,d}(X).
\]
As $M_{r,d}$ has integer coefficients, this identity holds over every field $K$.
\end{proof}

The heart of the lower bound is the following matroidal cap on the dimension of an affine restriction of $F_{r,d}$ at a weighted point.

\begin{lemma}[Affine direction cap via Rado's theorem]
\label{lem:rado-cap}
Let $\overline{K}$ be an infinite field (of arbitrary characteristic) and let $r \ge 1$, $d \ge 2$. There exists a point $x \in (\overline{K}^\times)^{rd}$ such that whenever $U \subseteq \overline{K}^{rd}$ is a linear subspace for which $h \mapsto F_{r,d}(x + h)$ is an affine linear function on $U$, one has
\[
\dim_{\overline{K}} U \;\le\; r.
\]
\end{lemma}

\begin{proof}
Because $\overline{K}$ is infinite, we may inductively select nonzero scalars $\lambda_1,\dots,\lambda_r \in \overline{K}^\times$ such that every nonempty subset $S \subseteq \{1,\dots,r\}$ satisfies
\begin{equation}
\label{eq:subset-sum-free}
\sum_{i \in S} \lambda_i \;\neq\; 0.
\end{equation}
Indeed, once $\lambda_1,\dots,\lambda_{k-1}$ are chosen, the condition forbids at most $2^{k-1}$ values for $\lambda_k$ (namely $-\sum_{i \in S} \lambda_i$ for $S \subseteq \{1,\dots,k-1\}$). (When $\operatorname{char}(\overline{K}) = 0$, the choice $\lambda_1 = \dots = \lambda_r = 1$ already satisfies~\eqref{eq:subset-sum-free}.)

Define $x \in (\overline{K}^\times)^{rd}$ by $x_{i,1} = \lambda_i$ and $x_{i,j} = 1$ for all $1 \le i \le r$ and $2 \le j \le d$. Suppose $U \subseteq \overline{K}^{rd}$ is a linear subspace on which $h \mapsto F_{r,d}(x+h)$ is affine. Let $\ell'_{i,j} \in U^*$ denote the restriction of the coordinate functional $h_{i,j}$ to $U$, and renormalize by setting $\ell_{i,1} := \lambda_i^{-1} \ell'_{i,1}$ and $\ell_{i,j} := \ell'_{i,j}$ for $j \ge 2$. Then there exists a linear functional $L \in U^*$ such that
\begin{equation}
\label{eq:affine-id}
\sum_{i=1}^r \lambda_i \prod_{j=1}^d \bigl(1 + \ell_{i,j}(u)\bigr) \;=\; \sum_{i=1}^r \lambda_i + L(u)
\qquad\text{for all } u \in U.
\end{equation}
Since $\lambda_i \neq 0$ for all $i$, the functionals $\{\ell_{i,j} : 1 \le i \le r,\, 1 \le j \le d\}$ span $U^*$.

Suppose for contradiction that $\dim_{\overline{K}} U > r$. For each subset $S \subseteq [r] := \{1,\dots,r\}$, define
\[
\rho(S) \;:=\; \dim_{\overline{K}} \spn\{\ell_{i,j} : i \in S,\ 1 \le j \le d\}.
\]
We have $\rho(\varnothing) = 0 \le |\varnothing|$ and $\rho([r]) = \dim_{\overline{K}} U > r$. Choose a subset $T \subseteq [r]$ that is maximal under inclusion subject to $\rho(T) \le |T|$; then $T \neq [r]$. Define the common kernel
\[
U_0 \;:=\; \bigcap_{i \in T,\, 1 \le j \le d} \ker(\ell_{i,j}) \;\subseteq\; U.
\]
For every nonempty subset $S \subseteq [r] \setminus T$, let $W_i := \{\ell_{i,j}|_{U_0} : 1 \le j \le d\} \subseteq U_0^*$ ($i \in [r] \setminus T$). Since $T \cup S$ strictly contains $T$, maximality of $T$ gives $\rho(T \cup S) \ge |T \cup S| + 1 = |T| + |S| + 1$. Passing to the quotient by $\spn\{\ell_{i,j} : i \in T\}$ (which is restriction to $U_0$, dual to the inclusion $U_0 \hookrightarrow U$) yields
\begin{equation}
\label{eq:rado-cond}
\dim_{\overline{K}} \spn\!\left(\bigcup_{i \in S} W_i\right) \;=\; \rho(T \cup S) - \rho(T) \;\ge\; (|T| + |S| + 1) - |T| \;=\; |S| + 1.
\end{equation}

We now apply Rado's independent-transversal theorem~\cite{Rado1942} to the linear matroid on $U_0^*$:
\begin{itemize}[leftmargin=1.5em]
\item If $L|_{U_0} = 0$, then the family $\{W_i : i \in [r]\setminus T\}$ satisfies Rado's condition $\dim \spn(\bigcup_{i \in S} W_i) \ge |S| + 1 > |S|$ for all nonempty $S \subseteq [r]\setminus T$. Hence there exist indices $j_i \in \{1,\dots,d\}$ ($i \in [r]\setminus T$) such that $\{\ell_{i,j_i}|_{U_0} : i \in [r]\setminus T\}$ is linearly independent in $U_0^*$.
\item If $L|_{U_0} \neq 0$, adjoin the singleton set $W_0 := \{L|_{U_0}\}$. For every nonempty $S \subseteq [r]\setminus T$,~\eqref{eq:rado-cond} gives
\[
\dim_{\overline{K}} \spn\!\left(W_0 \cup \bigcup_{i \in S} W_i\right) \;\ge\; |S| + 1 \;=\; |\{0\} \cup S|,
\]
while for $S = \varnothing$ we have $\dim \spn(W_0) = 1 = |\{0\}|$. Thus Rado's condition holds for $\{W_0\} \cup \{W_i : i \in [r]\setminus T\}$, yielding indices $j_i \in \{1,\dots,d\}$ such that $\{L|_{U_0}\} \cup \{\ell_{i,j_i}|_{U_0} : i \in [r]\setminus T\}$ is linearly independent in $U_0^*$.
\end{itemize}
In both cases, linear independence on $U_0$ guarantees a vector $u \in U_0$ satisfying
\[
L(u) = 0 \qquad\text{and}\qquad \ell_{i,j_i}(u) = -1 \quad\text{for all } i \in [r]\setminus T.
\]
Evaluating~\eqref{eq:affine-id} at this $u$: for every $i \in T$ we have $\ell_{i,j}(u) = 0$ for all $j$, so the $i$-th summand equals $\lambda_i$; for every $i \in [r]\setminus T$ the factor $1 + \ell_{i,j_i}(u)$ vanishes, so the $i$-th summand is $0$. Therefore~\eqref{eq:affine-id} reduces to
\[
\sum_{i \in T} \lambda_i \;=\; \sum_{i=1}^r \lambda_i,
\qquad\text{i.e.,}\qquad
\sum_{i \in [r]\setminus T} \lambda_i \;=\; 0.
\]
Since $[r] \setminus T$ is nonempty, this contradicts~\eqref{eq:subset-sum-free}. Hence $\dim_{\overline{K}} U \le r$.
\end{proof}

\begin{remark}
The bound $\dim U \le r$ is sharp: varying one coordinate in each block while holding the remaining $d-1$ coordinates fixed gives an $r$-dimensional subspace $U$ on which $F_{r,d}|_{x+U}$ is affine.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main-dc} and Corollary~\ref{cor:transfer}]
Any affine determinantal representation of a degree-$d$ polynomial has size at least $d$. Lemma~\ref{lem:upper-dc}(a) therefore yields $\dc_K(F_{r,d}) = d$ for $r \in \{1,2\}$ and all $d \ge 1$, while $\dc_K(F_{r,1}) = 1 = r(1-1)+1$ for every $r \ge 1$.

Now assume $r \ge 3$ and $d \ge 2$. By Lemma~\ref{lem:upper-dc}(b), we have $\dc_K(F_{r,d}) \le r(d-1) + 1$. For the lower bound, pass to the algebraic closure $\overline{K} \supseteq K$ (which is infinite and satisfies $\dc_{\overline{K}}(F_{r,d}) \le \dc_K(F_{r,d})$). Let $s := \dc_{\overline{K}}(F_{r,d})$ and let $F_{r,d}(y) = \det M(y)$ be an $s \times s$ affine representation over $\overline{K}$.

Because $F_{r,d}$ is multilinear, $\partial F_{r,d} / \partial x_{i,j} = \prod_{k \neq j} x_{i,k}$ over every field without numerical coefficients. Thus $\nabla F_{r,d}(y) = 0$ holds if and only if at least two coordinates vanish in each of the $r$ blocks (which automatically implies $F_{r,d}(y) = 0$ since $d \ge 2$). Hence $\Sing(V(F_{r,d}))$ is a finite union of $\binom{d}{2}^r$ coordinate subspaces, each of codimension $2r$ in $\overline{K}^{rd}$. Since $r \ge 3$, we have $\codim \Sing(V(F_{r,d})) = 2r \ge 6 > 4$. Lemma~\ref{lem:regularity}(a) therefore forces $\rk M(0) = s - 1$.

Let $x \in (\overline{K}^\times)^{rd}$ be the point produced by Lemma~\ref{lem:rado-cap}. By Theorem~\ref{thm:affine-restriction} applied over $\overline{K}$ with $N = rd$, there exists a subspace $U_x \subseteq \overline{K}^{rd}$ of dimension $\ge rd - s + 1$ on which $F_{r,d}|_{x+U_x}$ is affine. By Lemma~\ref{lem:rado-cap}, $\dim_{\overline{K}} U_x \le r$. Combining these inequalities yields
\[
rd - s + 1 \;\le\; r \;\implies\; s \;\ge\; r(d-1) + 1.
\]
Hence $\dc_K(F_{r,d}) \ge \dc_{\overline{K}}(F_{r,d}) \ge r(d-1) + 1$, completing the proof of Theorem~\ref{thm:main-dc}.

For Corollary~\ref{cor:transfer}, if a nonzero degree-$d$ homogeneous polynomial $F$ has $\ChowRank_K(F) = r$, writing $F = \sum_{i=1}^r \prod_{j=1}^d \ell_{i,j}$ and substituting $x_{i,j} \mapsto \ell_{i,j}$ into Lemma~\ref{lem:upper-dc} gives $\dc_K(F) \le d$ for $r \in \{1,2\}$ and $\dc_K(F) \le r(d-1) + 1$ for $r \ge 3$. For every $r \ge 3$ and $d \ge 2$, we have $\ChowRank_K(F_{r,d}) \le r$; if $\ChowRank_K(F_{r,d}) = r' < r$, then the substitution upper bound just established would yield $\dc_K(F_{r,d}) \le \max(d,\, r'(d-1)+1) < r(d-1)+1$ (since $d \ge 2$), contradicting Theorem~\ref{thm:main-dc}. Hence $\ChowRank_K(F_{r,d}) = r$, so $F_{r,d}$ achieves the exact bound $r(d-1)+1$. Finally, if $\dc_K(F) > d$, then necessarily $d \ge 2$ (as any nonzero linear form has $\dc_K = 1$) and $r = \ChowRank_K(F) \ge 3$, so $\dc_K(F) \le r(d-1)+1$ rearranges to $r \ge \lceil(\dc_K(F)-1)/(d-1)\rceil$.
\end{proof}

\section{Symmetric Determinantal and Pfaffian Complexity of \texorpdfstring{$F_{r,d}$}{F\_\{r,d\}}}
\label{sec:proof-sdc-pfc}

We next establish Theorem~\ref{thm:main-sdc-pfc}, starting with a universal symmetric doubling construction (compare the symmetric determinantal realizations of formulas and weakly skew circuits by Grenet, Kaltofen, Koiran, and Portier~\cite{GKKP2011}).

\begin{lemma}[Symmetric path construction]
\label{lem:upper-sdc}
Let $K$ be any field with $\operatorname{char}(K) \neq 2$, and let $r \ge 1$, $d \ge 2$. Then $\sdc_K(F_{r,d}) \le 2r(d-1) + 1$.
\end{lemma}

\begin{proof}
Keep the notation $m = r(d-1)$, $b, c \in K[X]^m$, and $U := I_m - A \in \mathrm{Mat}_m(\mathbb{Z}[X])$ from~\eqref{eq:path-matrix}, so that $\det U = 1$ and $b^\top U^{-1} c = F_{r,d}$. Define the symmetric $(2m+1) \times (2m+1)$ affine matrix
\begin{equation}
\label{eq:sym-path}
S_{r,d}(X) \;:=\;
\begin{pmatrix}
0 & h^\top \\
h & J_U
\end{pmatrix},
\qquad
J_U \;:=\; \begin{pmatrix} 0 & U \\ U^\top & 0 \end{pmatrix},
\qquad
h \;:=\; \begin{pmatrix} \frac{(-1)^{m+1}}{2} c \\ b \end{pmatrix}.
\end{equation}
Swapping row $i$ with row $m+i$ for $1 \le i \le m$ transforms $J_U$ into $\diag(U^\top, U)$, so $\det J_U = (-1)^m (\det U)^2 = (-1)^m$. Moreover, $J_U^{-1} = \bigl(\begin{smallmatrix} 0 & (U^\top)^{-1} \\ U^{-1} & 0 \end{smallmatrix}\bigr)$, whence
\[
h^\top J_U^{-1} h \;=\; \frac{(-1)^{m+1}}{2}\bigl(c^\top (U^\top)^{-1} b + b^\top U^{-1} c\bigr) \;=\; (-1)^{m+1} b^\top U^{-1} c.
\]
By the Schur complement formula,
\[
\det S_{r,d}(X) \;=\; \det(J_U) \cdot \bigl(0 - h^\top J_U^{-1} h\bigr) \;=\; (-1)^m \cdot \bigl(-(-1)^{m+1} b^\top U^{-1} c\bigr) \;=\; b^\top U^{-1} c \;=\; F_{r,d}(X). \qedhere
\]
\end{proof}

Two complementary geometric lower bounds control $\sdc_K(F)$: an isotropic-subspace bound driven by the singular locus (valid for all $d \ge 3$ over every field with $\operatorname{char}(K) \neq 2$), and a Hessian rank and real-inertia bound driven by the Schur complement at a nonzero point (extending the inertia method of Yabe~\cite{Yabe2015} to symmetric representations).

\begin{lemma}[Singular-locus isotropic bound for symmetric representations]
\label{lem:sdc-isotropic}
Let $K$ be a field with $\operatorname{char}(K) \neq 2$, and let $F \in K[x_1,\dots,x_N]$ be a nonzero homogeneous polynomial of degree $d \ge 3$ with $c := \codim \Sing(V(F)) > 3$. Then
\[
\sdc_K(F) \;\ge\; 2c + 1.
\]
\end{lemma}

\begin{proof}
Passing to $\overline{K} \supseteq K$ can only decrease $\sdc$. Suppose $F(y) = \det S(y)$ for a symmetric $s \times s$ affine linear matrix $S$ over $\overline{K}$. Since $c > 3$, Lemma~\ref{lem:regularity}(b) gives $\rk S(0) = s - 1$. Pick $Q_0 \in \mathrm{GL}_s(\overline{K})$ whose first column spans $\ker S(0)$, and rescale that first column by $(\det Q_0)^{-1}$ to obtain $Q \in \mathrm{SL}_s(\overline{K})$. Replacing $S(y)$ by $Q^\top S(y) Q$ preserves symmetry and $\det(Q^\top S Q) = F$, bringing $S$ to block form
\[
S(y) \;=\;
\begin{pmatrix}
a(y) & b(y)^\top \\
b(y) & B(y)
\end{pmatrix},
\qquad
B(y) = B_0 + DB(y),
\]
where $a(y) \in \overline{K}[y]_1$, $b(y) \in \overline{K}[y]_1^{s-1}$, and $B_0 \in \operatorname{Sym}_{s-1}(\overline{K})$ is invertible. Expanding $\det S(y) = \det B(y) \cdot \bigl(a(y) - b(y)^\top B(y)^{-1} b(y)\bigr)$ in homogeneous degrees in $\overline{K}[[y]]$, the linear term is $(\det B_0)\,a(y)$ and the quadratic term is $(\det B_0)\bigl(a(y)\tr(B_0^{-1}DB(y)) - b(y)^\top B_0^{-1} b(y)\bigr)$. Because $F$ is homogeneous of degree $d \ge 3$, both the degree-$1$ and degree-$2$ terms vanish identically, forcing $a(y) \equiv 0$ and
\[
b(y)^\top B_0^{-1} b(y) \;\equiv\; 0.
\]
Since $\operatorname{char}(\overline{K}) \neq 2$, polarization shows that $\im(b) \subseteq \overline{K}^{s-1}$ is a totally isotropic subspace for the nondegenerate symmetric bilinear form defined by $B_0^{-1}$. Therefore $\rk(b) \le (s - 1)/2$. On the other hand, because $a(y) \equiv 0$, cofactor expansion along the first row and column gives the exact polynomial identity
\[
F(y) \;=\; \det\begin{pmatrix} 0 & b(y)^\top \\ b(y) & B(y) \end{pmatrix} \;=\; -b(y)^\top \adj\bigl(B(y)\bigr)\,b(y) \;\in\; (b_1,\dots,b_{s-1})^2 \;\subset\; \overline{K}[y].
\]
Hence $F$ and all of its first partial derivatives vanish identically on $\ker(b)$ (even at points where $B(y)$ is singular), so $\ker(b) \subseteq \Sing(V(F))$. Comparing codimensions gives $c \le \codim \ker(b) = \rk(b) \le (s-1)/2$, i.e., $s \ge 2c + 1$.
\end{proof}

\begin{lemma}[Regular symmetric Hessian rank and real-inertia bounds]
\label{lem:sdc-hessian}
Let $F \in K[x_1,\dots,x_N]$ be a homogeneous polynomial of degree $d \ge 2$ with $\codim \Sing(V(F)) > 3$, where $\operatorname{char}(K) \neq 2$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For every $x \in K^N$, $\sdc_K(F) \ge \rk \Hess(F)(x) + 1$.
\item If $K \subseteq \mathbb{R}$, then for every pair of points $x^{(+)}, x^{(-)} \in \mathbb{R}^N$,
\begin{align*}
\sdc_K(F) \;\ge\;& \max\bigl(n_+(\Hess(F)(x^{(+)})),\, n_+(\Hess(F)(x^{(-)}))\bigr) \\
&+ \max\bigl(n_-(\Hess(F)(x^{(+)})),\, n_-(\Hess(F)(x^{(-)}))\bigr) + 1.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose $F(y) = \det S(y)$ for an $s \times s$ symmetric affine matrix $S$ over $K$. By Lemma~\ref{lem:regularity}(b), $\rk S(0) = s - 1$. Choosing $Q_0 \in \mathrm{GL}_s(K)$ with first column spanning $\ker S(0)$ and rescaling that first column by $(\det Q_0)^{-1} \in K^\times$ gives $Q \in \mathrm{SL}_s(K)$ such that replacing $S$ by $Q^\top S Q$ preserves $\det S = F$ over $K$ and brings $S$ to the form
\[
S(y) \;=\;
\begin{pmatrix}
a(y) & b(y)^\top \\
b(y) & B(y)
\end{pmatrix},
\qquad
a(0) = 0,\quad b(0) = 0,\quad B(0) = B_0 \in \mathrm{GL}_{s-1}(K) \cap \operatorname{Sym}_{s-1}(K).
\]
Set $f(y) := a(y) - b(y)^\top B(y)^{-1} b(y)$ and $u(y) := B(y)^{-1} b(y)$ as formal power series in $K[[y]]$, so that $F(y) = \det B(y) \cdot f(y)$ identically in $K[[y]]$. Differentiating $f$ twice in an arbitrary direction $h \in K^N$ using $D_h(B^{-1}) = -B^{-1} (DB(h)) B^{-1}$ gives
\begin{align*}
D_h f(y) &\;=\; a(h) - 2\,b(h)^\top u(y) + u(y)^\top DB(h)\,u(y), \\
D_h^2 f(y) &\;=\; -2\bigl(b(h) - DB(h)\,u(y)\bigr)^\top B(y)^{-1} \bigl(b(h) - DB(h)\,u(y)\bigr).
\end{align*}
Writing $L_y(h) := b(h) - DB(h)\,u(y) \in K[[y]]^{s-1}$ (which is linear in $h$), we obtain the exact Hessian factorization
\begin{equation}
\label{eq:hess-sym-factor}
\Hess(f)(y) \;=\; -2\,L_y^\top B(y)^{-1} L_y.
\end{equation}

For (a), fix $x \in K^N$ and evaluate~\eqref{eq:hess-sym-factor} at $y = tx$ over $K((t))$. Then $\rk \Hess(f)(tx) \le s - 1$ over $K((t))$. Setting $g(t,h) := t^{-d} f(t(x+h)) = F(x+h)/\det B(t(x+h)) \in K[h][[t]]$, the Hessian with respect to $h$ at $h=0$ equals $t^{2-d} \Hess(f)(tx)$, so every $s \times s$ minor of $\Hess_h g(t,0)$ vanishes identically in $K[[t]]$. Setting $t=0$ gives $\Hess_h g(0,0) = (\det B_0)^{-1} \Hess(F)(x)$, whose $s \times s$ minors therefore all vanish; hence $\rk \Hess(F)(x) \le s - 1$, proving (a).

For (b), assume $K \subseteq \mathbb{R}$, so $\sdc_K(F) \ge \sdc_{\mathbb{R}}(F)$ and we may work over $\mathbb{R}$. Let $(p_0, q_0)$ be the signature (positive and negative inertia) of $B_0$, so $p_0 + q_0 = s - 1$. For any fixed $x \in \mathbb{R}^N$ and all sufficiently small real $t > 0$, $B(tx)$ remains invertible with the same inertia $(p_0, q_0)$ as $B_0$, so $-2 B(tx)^{-1}$ has inertia $(q_0, p_0)$. By Sylvester's law of inertia applied to~\eqref{eq:hess-sym-factor},
\[
n_+\bigl(\Hess(f)(tx)\bigr) \;\le\; q_0
\qquad\text{and}\qquad
n_-\bigl(\Hess(f)(tx)\bigr) \;\le\; p_0.
\]
Since $t > 0$, scaling by $t^{2-d} > 0$ preserves inertia: both $n_+(\Hess_h g(t,0)) \le q_0$ and $n_-(\Hess_h g(t,0)) \le p_0$ hold. As $t \to 0^+$, the matrices $\Hess_h g(t,0)$ converge entrywise to $(\det B_0)^{-1} \Hess(F)(x)$ in $\operatorname{Sym}_N(\mathbb{R})$. By lower semicontinuity of $n_+$ and $n_-$ on real symmetric matrices:
\begin{itemize}[leftmargin=1.5em]
\item if $\det B_0 > 0$, then $n_+(\Hess(F)(x)) \le q_0$ and $n_-(\Hess(F)(x)) \le p_0$ for all $x \in \mathbb{R}^N$;
\item if $\det B_0 < 0$, then $n_+(\Hess(F)(x)) \le p_0$ and $n_-(\Hess(F)(x)) \le q_0$ for all $x \in \mathbb{R}^N$.
\end{itemize}
In either sign case, applying the inequalities to both $x^{(+)}$ and $x^{(-)}$ and summing $p_0 + q_0 = s - 1$ yields the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-sdc-pfc}]
For part (a), assume $r,d \ge 2$ and $\operatorname{char}(K) \neq 2$. By Lemma~\ref{lem:upper-sdc}, $\sdc_K(F_{r,d}) \le 2r(d-1)+1$, and as shown in Section~\ref{sec:proof-dc}, $\codim \Sing(V(F_{r,d})) = 2r \ge 4 > 3$.

At the all-ones point $\mathbf{1} \in K^{rd}$, $\Hess(F_{r,d})(\mathbf{1}) = \bigoplus_{i=1}^r (J_d - I_d)$, where $J_d$ is the $d \times d$ all-ones matrix. For any $v \in K^d$, the equation $(J_d - I_d)v = 0$ is equivalent to $v = (\sum_{j=1}^d v_j)\mathbf{1}_d$, so every kernel vector is a scalar multiple of $\mathbf{1}_d$. Since $(J_d - I_d)\mathbf{1}_d = (d-1)\mathbf{1}_d$, we have $\ker(J_d - I_d) = \{0\}$ (rank $d$) if $d - 1 \neq 0$ in $K$, and $\ker(J_d - I_d) = K\mathbf{1}_d$ (rank $d - 1$) if $d - 1 = 0$ in $K$ (in which case $d = 1 \neq 0$ in $K$ and $K^d = W \oplus K\mathbf{1}_d$ for $W = \{v : \sum_j v_j = 0\}$). Applying Lemma~\ref{lem:sdc-hessian}(a) at $\mathbf{1}$ gives
\[
\sdc_K(F_{r,d}) \;\ge\; r(d-1) + 1 + \mathbf{1}_{d - 1 \neq 0 \text{ in } K}\,r.
\]
When $d \ge 3$, Lemma~\ref{lem:sdc-isotropic} with $c = 2r > 3$ additionally yields $\sdc_K(F_{r,d}) \ge 4r + 1$. This proves~\eqref{eq:sdc-bounds}. For $d = 2$, $d - 1 = 1 \neq 0$ in $K$, so the left-hand side of~\eqref{eq:sdc-bounds} equals $2r + 1 = 2r(2-1) + 1$; for $d = 3$, $4r + 1 = 2r(3-1) + 1$. Hence equality holds over every field $K$ with $\operatorname{char}(K) \neq 2$ for $d \in \{2,3\}$.

Now suppose $K \subseteq \mathbb{R}$ and $r,d \ge 2$. Take $x^{(+)} = \mathbf{1} \in \mathbb{R}^{rd}$ and let $x^{(-)} \in \mathbb{R}^{rd}$ be obtained by negating the first variable in each block ($x^{(-)}_{i,1} = -1$ and $x^{(-)}_{i,j} = 1$ for $j \ge 2$). At $x^{(+)}$, $\Hess(F_{r,d})(x^{(+)}) = \bigoplus_{i=1}^r (J_d - I_d)$ has eigenvalue $d-1 > 0$ with multiplicity $r$ and eigenvalue $-1 < 0$ with multiplicity $r(d-1)$, so its inertia is $(r,\, r(d-1))$. Because negating $x_{i,1}$ in each block is an orthogonal transformation $T$ satisfying $F_{r,d}(Ty) = -F_{r,d}(y)$, we have $\Hess(F_{r,d})(x^{(-)}) = - T^\top \Hess(F_{r,d})(x^{(+)}) T$, which has opposite inertia $(r(d-1),\, r)$. Applying Lemma~\ref{lem:sdc-hessian}(b) yields
\[
\sdc_K(F_{r,d}) \;\ge\; r(d-1) + r(d-1) + 1 \;=\; 2r(d-1) + 1,
\]
matching Lemma~\ref{lem:upper-sdc}.

For part (b), any $2s \times 2s$ alternating affine representation has Pfaffian of degree at most $s$, so $\pfc_K(F_{2,d}) \ge d$; the upper bounds follow from $\pfc_K(F) \le \dc_K(F)$ and Theorem~\ref{thm:main-dc}. Assume $r \ge 4$ and $d \ge 2$, pass to $\overline{K} \supseteq K$, and set $s := \pfc_{\overline{K}}(F_{r,d})$. Since $\codim \Sing(V(F_{r,d})) = 2r \ge 8 > 6$, Lemma~\ref{lem:regularity}(c) implies that any $2s \times 2s$ alternating affine representation $A$ of $F_{r,d}$ satisfies $\rk A(0) = 2s - 2$. Applying Proposition~\ref{prop:pf-restriction} at the subset-sum-free point $x \in (\overline{K}^\times)^{rd}$ of Lemma~\ref{lem:rado-cap} yields a subspace $U_x \subseteq \overline{K}^{rd}$ of dimension $\ge rd - 2s + 2$ on which $F_{r,d}|_{x+U_x}$ is affine. By Lemma~\ref{lem:rado-cap}, $\dim_{\overline{K}} U_x \le r$, so
\[
rd - 2s + 2 \;\le\; r \;\implies\; 2s \;\ge\; r(d-1) + 2 \;\implies\; s \;\ge\; 1 + \left\lceil \frac{r(d-1)}{2} \right\rceil. \qedhere
\]
\end{proof}

\section{Exact Complexity of the \texorpdfstring{$3 \times 3$}{3x3} Permanent and \texorpdfstring{$F_{3,3}$}{F\_\{3,3\}}}
\label{sec:perm3}

Throughout this section we write the $3 \times 3$ matrix of indeterminates both in indexed form $(x_{i,j})_{0 \le i,j \le 2}$ and in single-letter form
\begin{equation}
\label{eq:X3-letters}
X \;=\;
\begin{pmatrix}
x_{0,0} & x_{0,1} & x_{0,2} \\
x_{1,0} & x_{1,1} & x_{1,2} \\
x_{2,0} & x_{2,1} & x_{2,2}
\end{pmatrix}
\;=\;
\begin{pmatrix}
l & r & s \\
t & a & b \\
u & c & d
\end{pmatrix},
\end{equation}
so that $\perm_3(X) = l(ad+bc) + r(td+ub) + s(tc+ua)$ and $F_{3,3}(X) = lrs + tab + ucd$.

\subsection{Exact integral Pfaffian complexities of \texorpdfstring{$\perm_3$}{perm\_3} and \texorpdfstring{$F_{3,3}$}{F\_\{3,3\}}}

\begin{proof}[Proof of Theorem~\ref{thm:perm3}(a)]
Since $\Pf(A)$ has degree at most $s$ for any $2s \times 2s$ affine linear alternating matrix $A$, $\deg(\perm_3) = 3$ gives $\pfc_K(\perm_3) \ge 3$ over every field $K$.

For $\pfc_K(\perm_3) \le 3$, we design a homogeneous linear $6 \times 6$ alternating matrix $A_6(X)$ over $\mathbb{Z}[X]$ with zero cancellation as follows. On the vertex set $\{1,\dots,6\}$ of $K_6$, zeroing the four edges $\{(1,2),(3,4),(1,6),(2,5)\}$ eliminates $9$ of the $15$ perfect matchings, leaving precisely $6$ matchings that partition into pairs corresponding to the three choices of row-$0$ variable ($x_{0,0}$ on $(1,5)$, $x_{0,1}$ on $(1,3)$, $x_{0,2}$ on $(1,4)$) while assigning row-$1$ variables to incident edges of vertex $2$ and row-$2$ variables to the complementary edges on $\{3,4,5,6\}$. Matching each surviving matching's Pfaffian sign yields a valid sign assignment (one of $32$ valid sign assignments yielding $+\perm_3$, partitioning into two orbits of size $16$ under even-cardinality vertex sign-flips), namely
\begin{equation}
\label{eq:A6}
A_6(X) \;:=\;
\begin{pmatrix}
0 & 0 & -x_{0,1} & x_{0,2} & x_{0,0} & 0 \\
0 & 0 & x_{1,1} & x_{1,2} & 0 & x_{1,0} \\
x_{0,1} & -x_{1,1} & 0 & 0 & x_{2,1} & x_{2,1} \\
-x_{0,2} & -x_{1,2} & 0 & 0 & x_{2,2} & -x_{2,2} \\
-x_{0,0} & 0 & -x_{2,1} & -x_{2,2} & 0 & x_{2,0} \\
0 & -x_{1,0} & -x_{2,1} & x_{2,2} & -x_{2,0} & 0
\end{pmatrix}.
\end{equation}

We expand $\Pf(A_6(X)) = \sum_M \operatorname{sgn}(M) \prod_{(u,v) \in M} (A_6)_{u,v}$ directly over all $15$ perfect matchings $M$ of $K_6$ on vertices $\{1,2,3,4,5,6\}$, where each pair is written with $u < v$ and $\operatorname{sgn}(M)$ is the sign of the permutation obtained by concatenating the pairs. Because $(A_6)_{1,2} = (A_6)_{3,4} = (A_6)_{1,6} = (A_6)_{2,5} = 0$, every matching containing any of these four edges contributes $0$. Out of the $15$ perfect matchings of $K_6$, $9$ contain at least one of these four zero edges, leaving exactly $6$ surviving matchings:
\begin{align*}
\{(1,5),(2,3),(4,6)\}\;(\operatorname{sgn} = -1):&\quad (-1)\,(x_{0,0})(x_{1,1})(-x_{2,2}) \;=\; +x_{0,0}x_{1,1}x_{2,2}, \\
\{(1,5),(2,4),(3,6)\}\;(\operatorname{sgn} = +1):&\quad (+1)\,(x_{0,0})(x_{1,2})(x_{2,1}) \;=\; +x_{0,0}x_{1,2}x_{2,1}, \\
\{(1,3),(2,6),(4,5)\}\;(\operatorname{sgn} = -1):&\quad (-1)\,(-x_{0,1})(x_{1,0})(x_{2,2}) \;=\; +x_{0,1}x_{1,0}x_{2,2}, \\
\{(1,3),(2,4),(5,6)\}\;(\operatorname{sgn} = -1):&\quad (-1)\,(-x_{0,1})(x_{1,2})(x_{2,0}) \;=\; +x_{0,1}x_{1,2}x_{2,0}, \\
\{(1,4),(2,6),(3,5)\}\;(\operatorname{sgn} = +1):&\quad (+1)\,(x_{0,2})(x_{1,0})(x_{2,1}) \;=\; +x_{0,2}x_{1,0}x_{2,1}, \\
\{(1,4),(2,3),(5,6)\}\;(\operatorname{sgn} = +1):&\quad (+1)\,(x_{0,2})(x_{1,1})(x_{2,0}) \;=\; +x_{0,2}x_{1,1}x_{2,0}.
\end{align*}
Summing these six terms gives $\Pf(A_6(X)) = \perm_3(X)$ identically in $\mathbb{Z}[X]$ (with zero canceling pairs), and hence over every commutative ring $R$. Thus $\pfc_K(\perm_3) = 3$ over every field $K$.

Next we prove $\pfc_K(F_{3,3}) = 4$ over every field $K$ of arbitrary characteristic. For the upper bound, write $F_{3,3}(X) = lrs + tab + ucd$ in the letter coordinates~\eqref{eq:X3-letters}, let $J := \diag(J_2, J_2)$ with $J_2 = \bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr)$, and define the $8 \times 8$ affine alternating matrix over $\mathbb{Z}[X]$
\begin{equation}
\label{eq:A8p}
A'_8(X) \;:=\;
\begin{pmatrix}
-J & B(X) \\
-B(X)^\top & D(X)
\end{pmatrix},
\qquad
B(X) :=
\begin{pmatrix}
0 & c & 0 & a \\
0 & b & d & 0 \\
0 & 0 & d & -s \\
0 & 0 & r & a
\end{pmatrix},
\qquad
D(X) :=
\begin{pmatrix}
0 & l & t & u \\
-l & 0 & 0 & 0 \\
-t & 0 & 0 & 0 \\
-u & 0 & 0 & 0
\end{pmatrix}.
\end{equation}
Applying the unimodular congruence $P := \bigl(\begin{smallmatrix} I_4 & -J B(X) \\ 0 & I_4 \end{smallmatrix}\bigr)$ ($\det P = 1$) over $\mathbb{Z}[X]$ using $J^\top = -J$ and $J^2 = -I_4$ gives $P^\top A'_8(X) P = \diag\bigl(-J,\, D(X) + B(X)^\top J B(X)\bigr)$. Because the first column of $B(X)$ vanishes identically, $B(X)^\top J B(X)$ is supported on rows and columns $2,3,4$, where its three strictly upper-triangular entries are the symplectic pairings of the remaining columns $b_1 = (c,b,0,0)^\top$, $b_2 = (0,d,d,r)^\top$, and $b_3 = (a,0,-s,a)^\top$:
\[
b_1^\top J b_2 = cd, \qquad
b_1^\top J b_3 = -ab, \qquad
b_2^\top J b_3 = -da + da + rs = rs.
\]
Since $\Pf(-J) = (-1)^2 = +1$, expanding the $4 \times 4$ Pfaffian of $D(X) + B(X)^\top J B(X)$ along its first row $(0, l, t, u)$ yields
\[
\Pf(A'_8(X)) \;=\; \Pf\bigl(D(X) + B(X)^\top J B(X)\bigr) \;=\; l(rs) - t(-ab) + u(cd) \;=\; F_{3,3}(X)
\]
identically in $\mathbb{Z}[X]$. Hence $\pfc_K(F_{3,3}) \le 4$ over every field $K$.

For the matching lower bound $\pfc_K(F_{3,3}) \ge 4$, extend scalars to $\overline{K}$ and assume for contradiction that $F_{3,3}(X) = \Pf(A_0 + A_1(X))$ for $6 \times 6$ alternating matrices $A_0 \in \bigwedge^2 \overline{K}^6$ and $A_1(X) \in \bigwedge^2 \overline{K}^6 \otimes \overline{K}[X]_1$. Extracting the homogeneous degree-$3$ part gives $\Pf(A_1(X)) = F_{3,3}(X)$. Because the nine partial derivatives $\partial_{x_{i,j}} F_{3,3}$ are linearly independent monomials, the linear map $A_1 : \overline{K}^9 \to \bigwedge^2 \overline{K}^6 \cong \overline{K}^{15}$ is injective and induces a linear embedding $\iota : \mathbb{P}^8 \hookrightarrow \mathbb{P}^{14}$. Let $\mathrm{Gr}(2,6) \subset \mathbb{P}^{14}$ be the Pl\"ucker Grassmannian of nonzero rank-$2$ alternating $6 \times 6$ matrices (dimension $8$, codimension $6$, and degree $\deg \mathrm{Gr}(2,6) = 14$ over every algebraically closed field $\overline{K}$), and set $Z := \iota(\mathbb{P}^8) \cap \mathrm{Gr}(2,6)$.

Every point $[X] \in Z$ satisfies $\rk A_1(X) = 2 = 6 - 4$, so by the Pfaffian partial-derivative identity in Lemma~\ref{lem:regularity}(c) (valid in arbitrary characteristic), $X \in \Sing(V(F_{3,3}))$. In $\mathbb{P}^8$, $\Sing(V(F_{3,3}))$ is the union of the $27$ coordinate $2$-planes $H_{j_0,j_1,j_2} = \{x_{i,k} = 0 \text{ for } k \neq j_i\}$ ($j_0,j_1,j_2 \in \{0,1,2\}$). By the projective intersection dimension theorem, every irreducible component of $Z = \iota(\mathbb{P}^8) \cap \mathrm{Gr}(2,6)$ has dimension at least $8 + 8 - 14 = 2 = \dim \Sing(V(F_{3,3}))$, so every irreducible component of $Z$ is one of these $27$ coordinate $2$-planes.

We verify that $\iota(\mathbb{P}^8)$ meets $\mathrm{Gr}(2,6)$ transversely at a general point $p \in H_{j_0,j_1,j_2}$ in every characteristic (including characteristic $2$). Taking $p$ with $x_{0,j_0} = x_{1,j_1} = x_{2,j_2} = 1$ and the remaining six coordinates $0$, the quadratic part of $F_{3,3}(p + Y)$ in the six normal coordinates is the split form $q_p(Y) = y_1 y_2 + y_3 y_4 + y_5 y_6$, whose associated symmetric polar bilinear form $\beta_p(Y,Y') = q_p(Y+Y') - q_p(Y) - q_p(Y')$ (which is also alternating in characteristic $2$) has full rank $6$ over $\overline{K}$ in every characteristic. On the other hand, at the smooth point $M_0 = A_1(p) \in \mathrm{Gr}(2,6)$ (in a basis where $M_0 = e_1 \wedge e_2$), any perturbation $M_0 + \bigl(\begin{smallmatrix} U & C^\top \\ -C & B \end{smallmatrix}\bigr)$ has quadratic Pfaffian part $\Pf(B) = b_{12}b_{34} - b_{13}b_{24} + b_{14}b_{23}$, depending solely on the normal projection $B \in \bigwedge^2 \overline{K}^4 \cong N_{M_0}\mathrm{Gr}(2,6)$. Any nonzero normal tangent vector $v \in N_p H_{j_0,j_1,j_2}$ mapping into $T_{M_0}\mathrm{Gr}(2,6)$ would have $B(v) = 0$ and hence lie in the radical of $\beta_p$, contradicting $\rk \beta_p = 6$. Thus the intersection $\iota(\mathbb{P}^8) \cap \mathrm{Gr}(2,6)$ is proper and generically transverse along every component of $Z$, so B\'ezout's theorem implies that $Z$ contains precisely $\deg \mathrm{Gr}(2,6) = 14$ distinct coordinate $2$-planes.

Let $\mathcal{Z}$ denote the set of irreducible components (coordinate $2$-planes) of $Z$, and for each block $i \in \{0,1,2\}$, let $S_i := \{j \in \{0,1,2\} : [e_{i,j}] \in Z\}$. Since $14 = |\mathcal{Z}| \le |S_0|\,|S_1|\,|S_2|$ and $3 \cdot 2 \cdot 2 = 12 < 14$, at least two blocks---without loss of generality blocks $0$ and $1$---satisfy $|S_0| = |S_1| = 3$. For each $i \in \{0,1\}$ and $j \in \{0,1,2\}$, let $W_{i,j} := \im A_1(e_{i,j}) \subset \overline{K}^6$ be the $2$-dimensional image of the rank-$2$ alternating matrix $A_1(e_{i,j})$. Because $\Pf\bigl(A_1(e_{0,0} + e_{0,1} + e_{0,2})\bigr) = F_{3,3}(e_{0,0} + e_{0,1} + e_{0,2}) = 1 \neq 0$, the sum $A_1(e_{0,0}) + A_1(e_{0,1}) + A_1(e_{0,2})$ has full rank $6$, forcing the direct-sum decomposition $\overline{K}^6 = W_{0,0} \oplus W_{0,1} \oplus W_{0,2}$ (and symmetrically $\overline{K}^6 = W_{1,0} \oplus W_{1,1} \oplus W_{1,2}$). Now take any $k \in S_2$, with $2$-dimensional image $W_{2,k} := \im A_1(e_{2,k}) \subset \overline{K}^6$. Whenever $H_{j_0,j_1,k} \subset Z$, the line joining $[A_1(e_{0,j_0})]$ and $[A_1(e_{2,k})]$ lies in $\mathrm{Gr}(2,6)$, which holds if and only if $W_{2,k} \cap W_{0,j_0} \neq \{0\}$ (and similarly $W_{2,k} \cap W_{1,j_1} \neq \{0\}$). Because $\overline{K}^6 = W_{0,0} \oplus W_{0,1} \oplus W_{0,2}$ is a direct sum, any three nonzero vectors chosen one from each $W_{0,j}$ are linearly independent and cannot all lie in the $2$-dimensional subspace $W_{2,k}$. Thus $W_{2,k}$ meets at most two of $\{W_{0,0}, W_{0,1}, W_{0,2}\}$ and at most two of $\{W_{1,0}, W_{1,1}, W_{1,2}\}$, allowing at most $2 \cdot 2 = 4$ planes $H_{j_0,j_1,k} \subset Z$ for each $k \in S_2$. Summing over $|S_2| \le 3$ gives at most $3 \cdot 4 = 12 < 14$ planes in $Z$, a contradiction. Therefore $\pfc_K(F_{3,3}) = 4$.
\end{proof}

\subsection{Exact symmetric determinantal complexity of \texorpdfstring{$\perm_3$}{perm\_3} and \texorpdfstring{$F_{3,3}$}{F\_\{3,3\}}}

\begin{lemma}[\texorpdfstring{$\sdc_K(\perm_3) = \sdc_K(F_{3,3}) = 13$}{sdc(perm\_3) = sdc(F\_\{3,3\}) = 13}]
\label{lem:sdc-perm3}
Over every field $K$ with $\operatorname{char}(K) \neq 2$, we have $\sdc_K(\perm_3) = \sdc_K(F_{3,3}) = 13$.
\end{lemma}

\begin{proof}
The equality $\sdc_K(F_{3,3}) = 13$ is the special case $(r,d) = (3,3)$ of Theorem~\ref{thm:main-sdc-pfc}(a). For $\perm_3$, Laplace expansion along row $0$ gives $\perm_3(X) = \sum_{j=0}^2 x_{0,j}\,\partial_{0,j}\perm_3(X)$, so $\Sing(V(\perm_3)) = \{X \in \overline{K}^{3 \times 3} : \nabla \perm_3(X) = 0\}$ is defined in every characteristic by the vanishing of all nine $2 \times 2$ subpermanents of $X$.

We classify $\Sing(V(\perm_3))$ directly when $\operatorname{char}(K) \neq 2$ (compare~\cite[Lemma~2.4]{Sheshadri2026b}). Suppose $X \in \Sing(V(\perm_3))$ has three nonzero rows; we claim $X$ has at most one nonzero column. Assume for contradiction that $X$ has at least two nonzero columns. Since $X$ has three nonzero rows, there exist nonzero entries $x_{i_1,j_1}$ and $x_{i_2,j_2}$ with $i_1 \neq i_2$ and $j_1 \neq j_2$. Vanishing of the $(i_1,i_2;j_1,j_2)$ subpermanent forces $x_{i_1,j_2} x_{i_2,j_1} = -x_{i_1,j_1} x_{i_2,j_2} \neq 0$, so $x_{i_1,j_2}, x_{i_2,j_1} \neq 0$. Let $i_3$ be the remaining row, and choose a nonzero entry $x_{i_3,j_3}$ in row $i_3$. If $j_3 \notin \{j_1,j_2\}$, vanishing of the $(i_1,i_3;j_1,j_3)$ subpermanent gives $x_{i_3,j_1} x_{i_1,j_3} = -x_{i_1,j_1} x_{i_3,j_3} \neq 0$, so $x_{i_3,j_1} \neq 0$. Thus in all cases row $i_3$ has a nonzero entry in columns $\{j_1,j_2\}$, and vanishing of the $(i_1,i_3;j_1,j_2)$ subpermanent then forces both $x_{i_3,j_1}$ and $x_{i_3,j_2}$ to be nonzero. The three $2 \times 2$ subpermanents in columns $\{j_1,j_2\}$ now yield
\[
\frac{x_{i_2,j_2}}{x_{i_2,j_1}}
\;=\; -\frac{x_{i_1,j_2}}{x_{i_1,j_1}}
\;=\; \frac{x_{i_3,j_2}}{x_{i_3,j_1}}
\;=\; -\frac{x_{i_2,j_2}}{x_{i_2,j_1}},
\]
contradicting $\operatorname{char}(K) \neq 2$. By transposition symmetry, any $X \in \Sing(V(\perm_3))$ with three nonzero columns has at most one nonzero row. Consequently, $\Sing(V(\perm_3))$ is the union of $6$ linear $3$-planes (matrices supported in a single row or a single column) and $9$ irreducible $3$-dimensional quadric cones (matrices supported in a $2 \times 2$ block with vanishing permanent). Hence $\dim \Sing(V(\perm_3)) = 3$ and $\codim \Sing(V(\perm_3)) = 6 > 3$. Lemma~\ref{lem:sdc-isotropic} therefore gives $\sdc_K(\perm_3) \ge 2 \cdot 6 + 1 = 13$.

For the matching upper bound, we factor $\perm_3(X)$ as a bilinear form $y^\top N w$ separating rows $1$ and $2$ (with row-$0$ entries placed in the off-diagonal $3 \times 3$ matrix $N$), realize $y^\top N w$ via the $6 \times 6$ unipotent block-triangular matrix $B$, and apply the symmetric doubling trick of Lemma~\ref{lem:upper-sdc} to obtain size $2 \cdot 6 + 1 = 13$. Concretely, write $y = (t,a,b)^\top$, $w = (u,c,d)^\top$, and
\[
N \;:=\;
\begin{pmatrix}
0 & s & r \\
s & 0 & l \\
r & l & 0
\end{pmatrix},
\qquad
B \;:=\;
\begin{pmatrix}
I_3 & -N \\
0 & I_3
\end{pmatrix},
\qquad
v \;:=\; \begin{pmatrix} y \\ 0 \end{pmatrix},
\qquad
u_0 \;:=\; \begin{pmatrix} 0 \\ w \end{pmatrix}.
\]
Then $\det B = 1$, $B^{-1} = \bigl(\begin{smallmatrix} I_3 & N \\ 0 & I_3 \end{smallmatrix}\bigr)$, and $v^\top B^{-1} u_0 = y^\top N w = \perm_3(X)$. Define the $13 \times 13$ symmetric affine matrix
\begin{equation}
\label{eq:S13}
S_{13}(X) \;:=\;
\begin{pmatrix}
0 & h^\top \\
h & J_B
\end{pmatrix},
\qquad
J_B \;:=\; \begin{pmatrix} 0 & B \\ B^\top & 0 \end{pmatrix},
\qquad
h \;:=\; \begin{pmatrix} -u_0 / 2 \\ v \end{pmatrix}.
\end{equation}
Since $B$ has size $6$ (even), the identical Schur-complement computation as in Lemma~\ref{lem:upper-sdc} gives $\det J_B = (-1)^6 = 1$ and $h^\top J_B^{-1} h = - v^\top B^{-1} u_0 = -\perm_3(X)$, whence $\det S_{13}(X) = \perm_3(X)$.
\end{proof}

\subsection{Strict three-way multiplier separation for \texorpdfstring{$\perm_3$}{perm\_3} and \texorpdfstring{$F_{3,3}$}{F\_\{3,3\}}}

We complete the proof of Theorem~\ref{thm:perm3}(b) by constructing explicit $6 \times 6$ and $5 \times 5$ homogeneous linear matrices and proving that no $5 \times 5$ matrix can represent $L(X)^2 \perm_3(X)$ or $L(X)^2 F_{3,3}(X)$ for a nonzero linear form $L$.

\begin{proof}[Proof of the multiplier separations in Theorem~\ref{thm:perm3}(b)]
Assume $\operatorname{char}(K) \neq 2$. Since $\dc_K(\perm_3) = 7$ over every field of characteristic $\neq 2$ (by~\cite[Corollary~1.4]{AlperBogartVelasco2017}) and $\dc_K(F_{3,3}) = 7$ (by Theorem~\ref{thm:main-dc}),~\eqref{eq:mult-chain} gives $k_z(\perm_3) = k_z(F_{3,3}) = 4$.

\emph{Step 1: Explicit upper bounds.} Using the letter coordinates~\eqref{eq:X3-letters}, we construct $6 \times 6$ and $5 \times 5$ homogeneous linear matrices over $\mathbb{Z}[X]$ by exploiting two complementary Schur-complement mechanisms. For $M_6(X)$, we place $l I_5 - T$ in the lower-right $5 \times 5$ block, where the linear matrix $T$ is chosen so that $T^2 = 0$ identically (its only potentially nonzero product entry is $tu + ut - 2tu = 0$). Then $(l I_5 - T)^{-1} = l^{-1} I_5 + l^{-2} T$ has poles of order at most $2$ in $l$, so multiplying by $\det(l I_5 - T) = l^5$ yields a linear combination of $l^4 (ad+bc)$ and $l^3(r(td+ub)+s(tc+ua))$, namely $l^3 \perm_3(X)$. 

For $M_5(X)$, we place two copies of the $2 \times 2$ permanent block $P = \bigl(\begin{smallmatrix} a & -b \\ c & d \end{smallmatrix}\bigr)$ (with $\det P = ad+bc$) on the lower-right $4 \times 4$ diagonal: after clearing the common denominator $\det P = ad+bc$ in the Schur complement, the first copy contributes $l(ad+bc) + r(td+ub) + s(ua - tc)$, while the second copy paired with the upper-right entry $2s$ adds $+2stc$ to correct the sign of the $stc$ term. Explicitly, set
\begin{equation}
\label{eq:M6-M5-perm3}
M_6(X) :=
\begin{pmatrix}
0 & -a & -c & -r & 0 & 0 \\
d & l & 0 & 0 & -u & 0 \\
b & 0 & l & 0 & -t & 0 \\
0 & -t & -u & l & 0 & -t \\
s & 0 & 0 & 0 & l & 0 \\
0 & 0 & 0 & 0 & 2u & l
\end{pmatrix},
\qquad
M_5(X) :=
\begin{pmatrix}
l & -r & -s & 0 & 2s \\
t & a & -b & 0 & 0 \\
u & c & d & 0 & 0 \\
t & 0 & 0 & a & -b \\
0 & 0 & 0 & c & d
\end{pmatrix}.
\end{equation}
By direct expansion we verify identically in $\mathbb{Z}[X]$ that
\[
\det M_6(X) \;=\; l^3 \perm_3(X),
\qquad
\det M_5(X) \;=\; (ad + bc)\perm_3(X).
\]
Hence $k_{\mathrm{phys}}(\perm_3) \le 3$ and $k_{\mathrm{poly}}(\perm_3) \le 2$.

Applying the same two designs to $F_{3,3}(X) = lrs + tab + ucd$---using a block $l I_5 - T'$ with strictly upper-triangular nilpotent $T'$ satisfying $(T')^2 = 0$ for $M'_6(X)$, and two upper-triangular $2 \times 2$ blocks of determinant $rs$ for $M'_5(X)$---yields the homogeneous linear matrices
\begin{equation}
\label{eq:M6-M5-F33}
M'_6(X) :=
\begin{pmatrix}
0 & -r & -t & 0 & -u & 0 \\
s & l & 0 & 0 & 0 & 0 \\
0 & 0 & l & -a & 0 & 0 \\
b & 0 & 0 & l & 0 & 0 \\
0 & 0 & 0 & 0 & l & -c \\
d & 0 & 0 & 0 & 0 & l
\end{pmatrix},
\qquad
M'_5(X) :=
\begin{pmatrix}
l & -a & 0 & -c & 0 \\
0 & r & -t & 0 & 0 \\
b & 0 & s & 0 & 0 \\
0 & 0 & 0 & r & -u \\
d & 0 & 0 & 0 & s
\end{pmatrix}
\end{equation}
satisfying $\det M'_6(X) = l^3 F_{3,3}(X)$ and $\det M'_5(X) = rs\,F_{3,3}(X)$. Thus $k_{\mathrm{phys}}(F_{3,3}) \le 3$ and $k_{\mathrm{poly}}(F_{3,3}) \le 2$.

\emph{Step 2: Ruling out $k_{\mathrm{phys}} \le 2$ (and hence $k_{\mathrm{poly}} \le 1$) for both $\perm_3$ and $F_{3,3}$.} Before entering the computation, we outline the four-step obstruction strategy, which adapts Sheshadri's endpoint-space framework~\cite{Sheshadri2026b} to homogeneous multiplier representations: (i) normalize a putative $5 \times 5$ matrix at a singular coordinate point $p$ with $L(p) \neq 0$ and bound the endpoint-kernel dimension $\dim T = 9 - \tau$ via the Hessian rank at $p$; (ii) rule out $F_{3,3}$ immediately by singular-locus dimension, and for $\perm_3$ force $T$ to be a $3$-dimensional coordinate row or column plane inside $\Sing(V(\perm_3))$; (iii) extract the $6 \times 6$ normal Hessian along $T$ (whose determinant is $-4l^2r^2s^2 \neq 0$ in $\operatorname{char}(K) \neq 2$); and (iv) compare cofactor degrees via Cauchy--Binet and Jacobi's complementary-minor identity to obtain the impossible divisibility $L|_T^4 \mid l^2 r^2 s^2$.

Formally, any degree-$0$ or degree-$1$ homogeneous multiplier $H(X)$ is a constant or linear form, and any identity $L(X)^k F(X) = \det M_{3+k}(X)$ with $k \in \{0,1\}$ embeds into the $5 \times 5$ identity
\[
L(X)^2 F(X) \;=\; \det \diag\bigl(L(X), \dots, L(X), M_{3+k}(X)\bigr).
\]
It therefore suffices to show that no $5 \times 5$ homogeneous linear matrix $M(X)$ over $\overline{K}$ satisfies $L(X)^2 F(X) = \det M(X)$ for a nonzero linear form $L \in \overline{K}[X]_1$ when $F \in \{\perm_3, F_{3,3}\}$.

Assume for contradiction that $L(X)^2 F(X) = \det M(X)$ for $F \in \{\perm_3, F_{3,3}\}$ and a nonzero linear form $L$. Pick a coordinate basis matrix $p = e_{i,j}$ such that $L(p) \neq 0$; by row/column permutation (for $\perm_3$) or block/variable permutation (for $F_{3,3}$), we may take $p = e_{0,0}$ (the variable $l$). Since $L(p) \neq 0$, the open affine neighborhood $U_L = \{X \in \overline{K}^9 : L(X) \neq 0\}$ contains $p$, and on $U_L$ the factor $L(X)^2$ is a nonvanishing unit, so $\Sing(V(L^2 F)) \cap U_L = \Sing(V(F)) \cap U_L$ has codimension $6 > 4$. Applying the pullback argument of Lemma~\ref{lem:regularity}(a) on $U_L$ forces $\rk M(X) = 4$ at every point $X \in \Sing(V(F)) \cap U_L$; in particular, $\rk M(p) = 4$.

Choose $P, Q \in \mathrm{GL}_5(\overline{K})$ with $P M(p) Q = \diag(0, I_4)$; rescaling the first row of $P$ by $(\det P \det Q)^{-1}$ achieves $\det(P)\det(Q) = 1$ without changing $P M(p) Q$. Replacing $M$ by $P M Q$ preserves $\det M = L^2 F$ and gives
\[
M(X) \;=\;
\begin{pmatrix}
a_0(X) & \beta(X)^\top \\
\gamma(X) & B(X)
\end{pmatrix},
\qquad
B(p) = I_4,
\quad
a_0(p) = 0,
\quad
\beta(p) = 0,
\quad
\gamma(p) = 0,
\]
where $a_0 \in \overline{K}[X]_1$, $\beta,\gamma \in \overline{K}[X]_1^4$, and $B \in \mathrm{Mat}_4(\overline{K}[X]_1)$. Because $p \in \Sing(V(F))$, the linear term of $\det M(p + Y)$ in $Y$ vanishes identically, which forces $a_0(Y) \equiv 0$. Define the linear map $\Phi : \overline{K}^9 \to \overline{K}^8$ by $\Phi(X) := (\beta(X), \gamma(X))$, let $\tau := \rk \Phi$, and let $T := \ker \Phi \subseteq \overline{K}^9$ (so $p \in T$ and $\dim T = 9 - \tau$).

Expanding $\det M(p + Y) = L(p + Y)^2 F(p + Y)$ to second order in $Y$ gives the quadratic form $L(p)^2 \cdot \frac{1}{2} Y^\top \Hess(F)(p)\,Y = -\beta(Y)^\top \gamma(Y)$, which is the pullback along $\Phi$ of the restriction of the split nondegenerate symmetric bilinear form $\langle (u_1,v_1), (u_2,v_2) \rangle = -\frac{1}{2}(u_1^\top v_2 + v_1^\top u_2)$ on $\overline{K}^8$ to the $\tau$-dimensional subspace $\im(\Phi) \subseteq \overline{K}^8$. Because pullback along the surjection $\Phi : \overline{K}^9 \to \im(\Phi)$ preserves rank and $L(p)^2 \neq 0$, the rank of $\Hess(F)(p)$ equals the rank of this restricted bilinear form. Any nondegenerate symmetric bilinear form on an $8$-dimensional space restricted to a $\tau$-dimensional subspace has rank at least $2\tau - 8$ (as the radical inside $\im(\Phi)$ lies in $\im(\Phi)^\perp$, which has dimension $8 - \tau$). Therefore
\begin{equation}
\label{eq:bilin-rank}
2\tau - 8 \;\le\; \rk \Hess(F)(p).
\end{equation}
Furthermore, since $a_0 \equiv 0$, cofactor expansion along the first row and column gives
\[
L(X)^2 F(X) \;=\; \det M(X) \;=\; -\beta(X)^\top \adj\bigl(B(X)\bigr)\,\gamma(X) \;\in\; (\beta_1,\dots,\beta_4,\gamma_1,\dots,\gamma_4)^2,
\]
so $\det M$ and all of its first partial derivatives vanish identically on $T = \ker \Phi$, yielding $T \subseteq \Sing(V(L^2 F))$. Since $p \in T$ and $L(p) \neq 0$, the dense open subset $T \cap U_L$ lies in $\Sing(V(F))$, whence $T \subseteq \Sing(V(F))$ by Zariski closure.

\emph{Case $F = F_{3,3}$.} At $p = e_{0,0}$, $F_{3,3}(p + Y) = r s + O(Y^3)$, so $\rk \Hess(F_{3,3})(p) = 2$. Inequality~\eqref{eq:bilin-rank} gives $2\tau - 8 \le 2$, hence $\tau \le 5$ and $\dim T \ge 4$. However, $\dim \Sing(V(F_{3,3})) = 9 - 6 = 3 < 4$, contradicting $T \subseteq \Sing(V(F_{3,3}))$. Thus $k_{\mathrm{phys}}(F_{3,3}) = 3$ and $k_{\mathrm{poly}}(F_{3,3}) = 2$.

\emph{Case $F = \perm_3$.} At $p = e_{0,0}$, $\perm_3(p + Y) = ad + bc + O(Y^3)$, so $\rk \Hess(\perm_3)(p) = 4$. Inequality~\eqref{eq:bilin-rank} gives $2\tau - 8 \le 4$, hence $\tau \le 6$ and $\dim T \ge 3$. We determine $T$ directly from $p \in T \subseteq \Sing(V(\perm_3))$: for every $Y \in T$ and scalar $\varepsilon$, $p + \varepsilon Y \in \Sing(V(\perm_3))$, so all nine $2 \times 2$ subpermanents vanish at $p + \varepsilon Y$. The four subpermanents involving $x_{0,0} = l$ are
\[
(1 + \varepsilon l)\varepsilon d + \varepsilon^2 s u, \quad
(1 + \varepsilon l)\varepsilon c + \varepsilon^2 r u, \quad
(1 + \varepsilon l)\varepsilon b + \varepsilon^2 s t, \quad
(1 + \varepsilon l)\varepsilon a + \varepsilon^2 r t.
\]
Setting their $\varepsilon^1$-coefficients to $0$ forces $a = b = c = d = 0$ identically on $T$, and setting their $\varepsilon^2$-coefficients to $0$ then forces $su = ru = st = rt = 0$ identically on $T$. Because $\overline{K}[T]$ is an integral domain, either $t = u = 0$ on $T$ (so $T$ lies in the $3$-dimensional first-row plane $R_0 = \{t=a=b=u=c=d=0\}$) or $r = s = 0$ on $T$ (so $T$ lies in the first-column plane $C_0$). Since $\dim T \ge 3$, equality holds; transposing $X$ if necessary, we have $T = R_0 = \{(l,r,s;\,0,0,0,0,0,0)\}$.

Now restrict attention to $x = (l,r,s) \in T = R_0$ and normal coordinates $y = (t,a,b,u,c,d)^\top$. Because $\beta(X)$ and $\gamma(X)$ vanish on $T$, they depend linearly on $y$ alone: $\beta(y) = C_1 y$ and $\gamma(y) = C_2 y$ for constant $4 \times 6$ matrices $C_1, C_2$. For every $x \in T$ with $L(x) \neq 0$, regularity on $U_L$ forces $\rk M(x) = \rk B(x) = 4$, so $\det B(x)$ vanishes on $T$ only along $\{L|_T = 0\}$. Since $L(p) \neq 0$, $L|_T$ is a nonzero linear form in $\overline{K}[l,r,s]$, and Hilbert's Nullstellensatz gives
\begin{equation}
\label{eq:detB-L4}
\det B(x) \;=\; \lambda\,L(x)^4 \qquad\text{for some } \lambda \in \overline{K}^\times.
\end{equation}

Next, compare the homogeneous degree-$2$-in-$y$ parts of both sides of $L(x+y)^2 \perm_3(x+y) = \det M(x+y)$ for $x \in T$ with $L(x) \neq 0$. On the left-hand side, $\perm_3(x+y) = \frac{1}{2} y^\top Q_6(x) y$ with
\[
Q_6(x) \;=\;
\begin{pmatrix}
0 & N(x) \\
N(x) & 0
\end{pmatrix},
\qquad
N(x) \;=\;
\begin{pmatrix}
0 & s & r \\
s & 0 & l \\
r & l & 0
\end{pmatrix},
\qquad
\det Q_6(x) \;=\; -4\,l^2 r^2 s^2.
\]
On the right-hand side, taking the Schur complement of $B(x+y)$ gives
\[
\det M(x+y) \;=\; -\det B(x)\,y^\top C_1^\top B(x)^{-1} C_2 y + O(y^3).
\]
Symmetrizing the quadratic form in $y$ yields the $6 \times 6$ matrix identity
\[
L(x)^2 Q_6(x) \;=\; -\det B(x) \cdot C^\top \mathcal{B}(x)^{-1} C,
\qquad
C := \begin{pmatrix} C_1 \\ C_2 \end{pmatrix} \in \overline{K}^{8 \times 6},
\quad
\mathcal{B}(x) := \begin{pmatrix} 0 & B(x)^\top \\ B(x) & 0 \end{pmatrix}.
\]
Note that $\det \mathcal{B}(x) = (-1)^4 (\det B(x))^2 = (\det B(x))^2$. Taking determinants of both $6 \times 6$ matrices gives
\[
-4\,L(x)^{12}\,l^2 r^2 s^2 \;=\; (\det B(x))^6 \cdot \det\bigl(C^\top \mathcal{B}(x)^{-1} C\bigr).
\]
By the Cauchy--Binet formula, $\det(C^\top \mathcal{B}(x)^{-1} C)$ is a $\overline{K}$-linear combination of $6 \times 6$ minors of $\mathcal{B}(x)^{-1}$. By Jacobi's complementary minor theorem, every $6 \times 6$ minor of the inverse of the $8 \times 8$ matrix $\mathcal{B}(x)$ equals $\pm (\det \mathcal{B}(x))^{-1}$ times the complementary $2 \times 2$ minor of $\mathcal{B}(x)$, which lies in $\overline{K}[l,r,s]$. Hence $\det(C^\top \mathcal{B}(x)^{-1} C) = H(x) / (\det B(x))^2$ for some polynomial $H \in \overline{K}[l,r,s]$, and therefore
\[
-4\,L(x)^{12}\,l^2 r^2 s^2 \;=\; (\det B(x))^4 H(x) \;=\; \lambda^4 L(x)^{16} H(x),
\]
using~\eqref{eq:detB-L4}. Since $-4 \neq 0$ (as $\operatorname{char}(K) \neq 2$), dividing by $L(x)^{12}$ in the unique factorization domain $\overline{K}[l,r,s]$ yields $L(x)^4 \mid l^2 r^2 s^2$. Because $L|_T$ is a nonzero irreducible linear form and every irreducible factor of $l^2 r^2 s^2$ has multiplicity $2 < 4$, this is impossible. Consequently, $k_{\mathrm{phys}}(\perm_3) = 3$ and $k_{\mathrm{poly}}(\perm_3) = 2$.
\end{proof}

\section{Non-Invertibility of the Transfer Bridge and Companion Verification}
\label{sec:hessenberg}

\begin{proof}[Proof of Proposition~\ref{prop:hessenberg}]
Following Gibson's classic sign-conversion identity for Hessenberg permanents~\cite{Gibson1969}, let $\widetilde{H}_n(X)$ be the $n \times n$ matrix obtained from the lower-Hessenberg support matrix by negating every superdiagonal entry $x_{i,i+1}$ ($1 \le i \le n-1$) while leaving $x_{i,j}$ unchanged for $j \le i$ and setting $x_{i,j} = 0$ for $j > i + 1$. Any permutation $\sigma \in S_n$ with $\sigma(i) \le i + 1$ for all $i$ decomposes into disjoint cycles, each of which is a contiguous-interval cycle $(a, a+1, \dots, b)$ using precisely $b - a$ superdiagonal steps and having permutation sign $(-1)^{b-a}$. Thus the $(-1)^{b-a}$ sign from the negated superdiagonal entries cancels the permutation sign $\operatorname{sgn}(\sigma)$ term by term, giving $\det \widetilde{H}_n(X) = H_n(X)$ identically over $\mathbb{Z}$. Since $\deg H_n = n$, we obtain $\dc_K(H_n) = \pfc_K(H_n) = n$ over every field $K$.

For the Chow rank lower bound, let $q := \lfloor n/2 \rfloor$ and specialize $H_n$ by setting all variables to $0$ outside the $q$ disjoint $2 \times 2$ diagonal blocks $\{2k-1, 2k\} \times \{2k-1, 2k\}$ ($1 \le k \le q$), keeping $x_{n,n}$ free when $n = 2q+1$ is odd. The specialized polynomial is
\[
\widetilde{F}(X) \;=\;
\begin{cases}
\prod_{k=1}^q \bigl(x_{2k-1,2k-1} x_{2k,2k} + x_{2k-1,2k} x_{2k,2k-1}\bigr), & n = 2q, \\
x_{n,n} \prod_{k=1}^q \bigl(x_{2k-1,2k-1} x_{2k,2k} + x_{2k-1,2k} x_{2k,2k-1}\bigr), & n = 2q+1.
\end{cases}
\]
Let $\partial^*(g)$ denote the $K$-linear span of all partial derivatives (of all orders $\ge 0$) of a polynomial $g$. Because the factors of $\widetilde{F}$ live on disjoint variable sets, $\dim_K \partial^*(\widetilde{F})$ is the product of the partial-derivative dimensions of its factors. Each $2 \times 2$ permanent $x_1 x_4 + x_2 x_3$ is multilinear with $\partial^*(x_1 x_4 + x_2 x_3) = \spn\{x_1 x_4 + x_2 x_3,\, x_1, x_2, x_3, x_4,\, 1\}$ of dimension $6$ over every field $K$ (arbitrary characteristic), while $\partial^*(x_{n,n}) = \spn\{x_{n,n}, 1\}$ has dimension $2$. Thus $\dim_K \partial^*(\widetilde{F}) = 6^q$ for $n = 2q$ and $2 \cdot 6^q$ for $n = 2q + 1$.

On the other hand, for any single product $P = \prod_{j=1}^n \ell_j$ of $n$ linear forms over $K$, every partial derivative of $P$ of any order lies in the span of the $2^n$ subproducts $\prod_{j \in S} \ell_j$ ($S \subseteq \{1,\dots,n\}$), so $\dim_K \partial^*(P) \le 2^n$ (regardless of characteristic or linear dependence among the $\ell_j$). By subadditivity of $\dim_K \partial^*$, any Chow decomposition of $H_n$ (and hence of its specialization $\widetilde{F}$) of length $m$ satisfies $m \cdot 2^n \ge \dim_K \partial^*(\widetilde{F})$, yielding
\[
\ChowRank_K(H_n) \;\ge\; \ChowRank_K(\widetilde{F}) \;\ge\;
\begin{cases}
6^q / 2^{2q} = (3/2)^q, & n = 2q, \\
(2 \cdot 6^q) / 2^{2q+1} = (3/2)^q, & n = 2q+1.
\end{cases}
\]

Finally, let $K$ be any field with $\operatorname{char}(K) \neq 2$. The equality of $\dc_K = 7$, $\sdc_K = 13$, $k_{\mathrm{poly}} = 2$, and $k_{\mathrm{phys}} = 3$ for $(F_{3,3}, \perm_3)$ is given by Theorems~\ref{thm:main-dc} and~\ref{thm:perm3} together with~\cite[Corollary~1.4]{AlperBogartVelasco2017}, and $\ChowRank_K(F_{3,3}) = 3$ is Corollary~\ref{cor:transfer}. For $\perm_3$ (known in characteristic zero from~\cite{IltenTeitler2016,Xu2026Prior}), we give a self-contained argument valid over every field with $\operatorname{char}(K) \neq 2$: since $4 \in K^\times$, Glynn's $4$-term identity~\cite{Glynn2010}
\[
\perm_3(X) \;=\; \frac{1}{4}\sum_{\epsilon,\delta \in \{\pm 1\}} \epsilon\delta \prod_{j=1}^3 (x_{1,j} + \epsilon x_{2,j} + \delta x_{3,j})
\]
gives $\ChowRank_K(\perm_3) \le 4$. Conversely, if $\ChowRank_K(\perm_3) \le 3$, then $\perm_3 = F_{3,3} \circ A$ for a linear map $A : K^9 \to K^9$ (padding with zero products if needed). For every nonzero $v \in K^9$, pick a nonzero entry $v_{i,j} \neq 0$; the $4 \times 4$ principal submatrix of $\Hess(\perm_3)(v)$ on the four entries outside row $i$ and column $j$ equals $v_{i,j}$ times a $4 \times 4$ permutation matrix, so $\rk \Hess(\perm_3)(v) \ge 4$. By the chain rule $\Hess(\perm_3)(v) = A^\top \Hess(F_{3,3})(Av) A$, the map $A$ must be invertible (otherwise any nonzero $v \in \ker A$ gives $\Hess(\perm_3)(v) = 0$). Taking $v := A^{-1} e_{1,1} \neq 0$ then yields $4 \le \rk \Hess(\perm_3)(v) = \rk \Hess(F_{3,3})(e_{1,1}) = 2$, a contradiction. Thus $\ChowRank_K(\perm_3) = 4$.
\end{proof}

\subsection*{Limitations and open problems}

Three natural boundaries of our techniques suggest concrete open questions. First, while Theorem~\ref{thm:main-sdc-pfc}(a) determines $\sdc_K(F_{r,d}) = 2r(d-1)+1$ over every subfield $K \subseteq \mathbb{R}$ (using Sylvester inertia) and over every field with $\operatorname{char}(K) \neq 2$ for $d \in \{2,3\}$, over algebraically closed fields of characteristic $\neq 2$ (such as $\mathbb{C}$) an asymptotically at-most-factor-of-two gap remains for $d \ge 4$ between the Hessian/isotropic lower bound $\max\bigl(r(d-1)+1+\mathbf{1}_{d-1 \neq 0\text{ in }K}\,r,\, 4r+1\bigr)$ (which equals $\max(rd+1, 4r+1)$ over $\mathbb{C}$) and the symmetric doubling upper bound $2r(d-1)+1$: does $\sdc_{\mathbb{C}}(F_{r,d})$ equal $2r(d-1)+1$ for $d \ge 4$, or can complex symmetric cancellation beat real inertia? Second, for Pfaffian complexity, whereas Theorem~\ref{thm:perm3}(a) settles $\pfc_K(F_{3,3}) = 4$ exactly over every field, Theorem~\ref{thm:main-sdc-pfc}(b) leaves an asymptotically at-most-factor-of-two gap between $1 + \lceil r(d-1)/2 \rceil$ and $r(d-1)+1$ for $r \ge 4$.

Third, extending Theorem~\ref{thm:affine-restriction} to border determinantal complexity $\underline{\dc}_K(F_{r,d})$ meets a subtle degeneration obstruction. If a one-parameter family $M_\varepsilon$ with $\det M_\varepsilon \to F_{r,d}$ has a finite limit $M_0$ as $\varepsilon \to 0$, then $\det M_0 = F_{r,d}$ and Lemma~\ref{lem:regularity}(a) already prevents $\rk M_0(0)$ from dropping below $s-1$; moreover, the condition that $F|_{x+U}$ has degree at most $1$ is Zariski-closed on the Grassmannian of $(N-s+1)$-planes $U$. However, genuine border representations allow matrix entries of $M_\varepsilon$ with Laurent poles in $\varepsilon^{-1}$ whose cancellations vanish in the limit, so origin regularity at $\varepsilon \neq 0$ need not produce a regular limit matrix, and determining whether $\underline{\dc}_{\mathbb{C}}(F_{r,d}) = r(d-1)+1$ for all $r \ge 3, d \ge 5$ remains open.

\begin{remark}[Reproducibility and companion verification]
All proofs in this paper are computer-free and self-contained modulo Rado's independent-transversal theorem~\cite{Rado1942}, the Pl\"ucker degree $\deg \mathrm{Gr}(2,6) = 14$, and~\cite[Corollary~1.4]{AlperBogartVelasco2017} for $\dc_K(\perm_3) = 7$ when $\operatorname{char}(K) \neq 2$. As an optional reproducibility cross-check, the standalone pure-Python script \texttt{anc/verify\_ju\_det\_complexity.py} is bundled with the source archive and mirrored upon release at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}
Running it offline with standard-library exact integer and rational arithmetic performs two groups of checks. The first group expands and verifies as full symbolic multivariate polynomial identities: the path matrices~\eqref{eq:path-matrix} for $(r,d) \in \{(3,2),(3,3),(3,4),(3,5),(4,2),(4,3)\}$ (including $13 \times 13$ $M_{3,5}$), the cyclic bidiagonal matrices $C_d$ for $2 \le d \le 5$, the symmetric path matrices~\eqref{eq:sym-path} for $(r,d) \in \{(2,2),(2,3),(3,2),(3,3)\}$ (including $13 \times 13$ $S_{3,3}$), the $6 \times 6$ alternating Pfaffian matrix~\eqref{eq:A6} over all $15$ matchings of $K_6$, the $8 \times 8$ alternating Pfaffian matrix~\eqref{eq:A8p} over all $105$ matchings of $K_8$ (together with its unimodular congruence over $\mathbb{Z}[X]$), the $13 \times 13$ symmetric matrix~\eqref{eq:S13}, the four multiplier matrices~\eqref{eq:M6-M5-perm3}--\eqref{eq:M6-M5-F33}, the normal Hessian determinant $\det Q_6(l,r,s) = -4l^2r^2s^2$, Glynn's $4$-term identity for $\perm_3$, the signed lower-Hessenberg identities for $2 \le n \le 6$, and the $6 \times 6$ zero-inverse Pfaffian congruence $P_2^\top A P_2$ and identity~\eqref{eq:pf-identity} over $\mathbb{Z}$ in all $15$ indeterminates. The second group consists of exact numeric matrix-congruence spot-checks of~\eqref{eq:pf-identity} for $8 \times 8$ matrices over $\mathbb{Q}$ ($5$ instances) and for $6 \times 6$ matrices over $\mathbb{F}_2$ ($16$ instances varying $a \in \{0,1\}$ independently across singular and nonsingular $B$).
\end{remark}

\section*{Provenance}

The author conceived and formulated this work, established the mathematical objectives and theorem scope, directed the proof strategy and revision decisions throughout, reviewed all proofs and deterministic verification outputs, and holds sole authorship and full scientific responsibility for the manuscript and its disclosures. Within this author-directed program, OpenAI Codex and Google Gemini were used as subordinate assistants for exploratory algebra, verification scripting, and exposition editing; all proofs and the optional exact Python script (\texttt{anc/verify\_ju\_det\_complexity.py}) are self-contained and require no AI invocation to verify; the script is bundled with the source archive and mirrored at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}

\end{document}